\documentclass[11pt,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,mathtools,microtype,booktabs,enumitem}
\usepackage{graphicx}
\usepackage[section]{placeins}
\usepackage[numbers,sort&compress]{natbib}
\usepackage[letterpaper,margin=1in]{geometry}
\usepackage{xcolor,eso-pic}
\definecolor{slatenavy}{HTML}{4A607A}
\AddToShipoutPictureBG{\AtPageLowerLeft{\put(\LenToUnit{\dimexpr\paperwidth-13.3mm\relax},\LenToUnit{11mm}){\color{slatenavy}\rule{1.3mm}{1.3mm}}\put(\LenToUnit{\dimexpr\paperwidth-13.3mm\relax},\LenToUnit{\dimexpr\paperheight-12.3mm\relax}){\color{slatenavy}\rule{1.3mm}{1.3mm}}}}
\usepackage[colorlinks=true,urlcolor=blue,linkcolor=black,citecolor=black,hypertexnames=false]{hyperref}
\allowdisplaybreaks
\hypersetup{
  pdftitle={Even Perfect Lens Images and Velocity Dispersions Cannot Fix the Hubble Constant Without the Stellar Orbits},
  pdfauthor={Dave Goel}
}

\newtheorem{lemma}{Lemma}
\newtheorem{theorem}{Theorem}
\newtheorem{proposition}{Proposition}
\newtheorem{corollary}{Corollary}
\makeatletter\renewcommand{\paragraph}{\@startsection{paragraph}{4}{0pt}{0.6\baselineskip}{-0.6em}{\normalfont\itshape}}\makeatother

\newcommand{\dd}{\,\mathrm{d}}
\newcommand{\bth}{\boldsymbol{\theta}}
\newcommand{\bal}{\boldsymbol{\alpha}}
\newcommand{\bbe}{\boldsymbol{\beta}}
\newcommand{\Piso}{P_{\mathrm{iso}}}
\newcommand{\Giso}{G_{\mathrm{iso}}}
\newcommand{\Dd}{D_{\mathrm{d}}}
\newcommand{\Ds}{D_{\mathrm{s}}}
\newcommand{\Dds}{D_{\mathrm{ds}}}
\newcommand{\zd}{z_{\mathrm{d}}}

\title[Perfect lens images and dispersions cannot fix the Hubble constant]{Even Perfect Lens Images and Velocity Dispersions Cannot Fix the Hubble Constant Without the Stellar Orbits}
\author{Dave Goel}
\subjclass[2020]{Primary 85A05; Secondary 85A40, 31A15, 90C46}
\keywords{gravitational lensing, Hubble constant, time delays, mass-sheet degeneracy, stellar dynamics, velocity anisotropy, Jeans equation, distribution functions, magnification bounds, linear programming duality, harmonic measure}

\begin{document}

\maketitle

\begin{center}
\vspace{-1.2\baselineskip}
\footnotesize $\vphantom{1}$\href{https://doi.org/10.5281/zenodo.25783076}{December 30, 2026, 09:05 UTC}\footnotemark[1] \textperiodcentered{} \href{https://mathpreprints.org/BLPQC.ZCFFV}{mathpreprints.org/BLPQC.ZCFFV}
\end{center}
\vspace{0.5\baselineskip}

\begin{abstract}
Time delays between the images of a gravitationally lensed quasar give the Hubble constant $H_0$ if the mass of the lens galaxy is known. For forty years a degeneracy has stood in the way: different masses give the same images and different values of $H_0$. The motions of the stars in the lens are used to break it. We ask what is proved without a mass model.

Even perfect images and a perfect map of the velocity dispersion leave $H_0$ open. We construct spherical equilibrium galaxies with positive distribution functions that agree in their stars, in their dispersion at every radius, and in all images, arcs and flux ratios, but not in $H_0$. In a computed example, with positivity tested numerically, twins of one ordinary galaxy reach $0.92$ and $1.06$ times its $H_0$ with orbital anisotropies of only $|\beta|\le0.22$, a size found in nearby ellipticals. The two are $15$ per cent apart, more than the present disagreement of eight per cent between early-Universe and local measurements. At equal distance they differ only in the dark halo and in the orbits of the stars. For every finite number of velocity moments and finitely many images there are galaxies in which some freedom in $H_0$ remains.

What is missing is the shape of the stellar orbits. For a spherical lens in any external convergence and shear, we give an exact formula for the delay between two images away from the centre: a known multiple of the distance to the lens times the sum of two terms, an integral that contains only the image positions, the starlight and the dispersion map, and a term linear in the pressure anisotropy of the stars. No mass profile enters. If the orbits are known and the delay is not zero, the formula gives $H_0$ in a flat $\Lambda$CDM universe of known matter density. The formula also tells observers which stars to measure: only those outside the inner image count. If the anisotropy is known only up to a limit $|\beta|\le b<1$, then, under mild conditions on the light and the map, the extreme delays among all solutions of the Jeans equation are attained, and a duality theorem bounds them to any accuracy. In a typical example with $|\beta|\le0.1$ and a density that falls outward, these solutions still allow values of $H_0$ from about $18$ per cent below to about $20$ per cent above the isotropic one. For the lens RXJ1131$-$1231, treated as a sphere whose density falls outward, the Jeans equation, the public dispersions, the Einstein angle and one delay allow any $H_0$ from about $34$ to about $83$ km\,s$^{-1}$\,Mpc$^{-1}$ ($\Delta\chi^2\le1$) if the anisotropy lies between $-0.25$ and $0.24$.

The mass itself can be bounded for lenses of any shape. Without an outer field, no lens of given mass, wherever that mass lies, magnifies a uniform disc, all its images counted, more than a uniform sheet of the right size, a plain magnifying glass, does. The sharp ceiling is $\frac14\bigl(1+\sqrt{1+4\theta_M^2/s^2}\bigr)^2$ for a disc of radius $s$, where $\theta_M$ is the Einstein angle of a point with the total mass of the lens. For a ring of any shape, the outline and the source radius alone bound the mass, up to the tide of the mass outside.\footnotemark[2]
\end{abstract}
\footnotetext[1]{\raggedright Public chronology (UTC; \href{https://mathpreprints.org/BLPQC.ZCFFV}{mathpreprints.org/BLPQC.ZCFFV} and \href{https://github.com/david44hello/paper_lensing_hubble_constant/tree/main/timestamps}{timestamp proofs}):
\begin{itemize}[leftmargin=1.05em,topsep=0.5pt,itemsep=0.2pt,parsep=0pt]\raggedright
\item \textbf{2026-12-30, 09:05 UTC} --- v1: \href{https://doi.org/10.5281/zenodo.25783076}{doi:10.5281/zenodo.25783076} (latest \href{https://doi.org/10.5281/zenodo.25783075}{25783075}) \textperiodcentered{} \href{https://github.com/david44hello/paper_lensing_hubble_constant/tree/v1}{GitHub v1}
\end{itemize}}
\footnotetext[2]{\raggedright \mathchardef\UrlBigBreakPenalty=10000 \renewcommand{\UrlFont}{\ttfamily\scriptsize}Lean source link (when available): \url{https://github.com/david44hello/paper_lensing_hubble_constant/tree/main/lean}}
\setcounter{footnote}{2}

\section{Introduction}\label{sec:intro}

Early-Universe and local measurements of the cosmic expansion rate disagree by about eight per cent~\cite{planck2020,riess2022}. Time delays between the images of a strongly lensed quasar measure it independently of both~\cite{refsdal1964,treu2016}. The obstacle has been known for forty years. Adding a uniform sheet of mass to a lens, and rescaling the rest, leaves the images and their flux ratios unchanged but alters the delays~\cite{falco1985,gorenstein1988,schneider2013}. Since mass cannot be negative, this step also gives an upper bound on $H_0$ in some lens models~\cite{falco1985,gorenstein1988}. The motions of the stars in the lens galaxy are used to break this degeneracy, and present analyses combine them with a family of mass models and an assumption on the shapes of the stellar orbits~\cite{birrer2020,tdcosmo2026}.

This paper asks what the observations prove without a mass model. The mass profile is left free; for the stellar motions the galaxy is taken as a steady sphere. Two questions have to be kept apart. What do perfect data determine? And how far can the answer move if one stated assumption is relaxed? We address both for a spherical lens galaxy, also with a constant external convergence and shear, and we then turn to lenses of any shape.

\begin{figure}[t]
\centering
\includegraphics[width=0.92\textwidth]{twins.pdf}
\caption{Three galaxies that look the same and give different Hubble constants: the first galaxy of Section~\ref{sec:twins} and its twins with $\lambda=0.94$ and $1.06$, where $\lambda$ is the factor by which $H_0$ changes. Radii are in units of the Einstein angle. (a) Line-of-sight dispersion, in units in which the constant of gravity is $1$ and masses are measured in $\theta_E^2$. (b) Source position reached from an image at angle $\theta$, divided by $\lambda$; the curves coincide wherever there are images. (c) Total density relative to the first galaxy; Table~\ref{tab:twins} gives the ratio of the dark densities. (d) Orbital anisotropy.}
\label{fig:twins}
\end{figure}

\paragraph{Main results.} The answers are the following.\nopagebreak
\begin{enumerate}[label=(\alph*),leftmargin=2.2em,beginpenalty=10000]
\item \emph{Perfect images and dispersions do not fix $H_0$.} Theorem~\ref{thm:twins} gives pairs of spherical equilibrium galaxies, with positive distributions of stars and of dark matter, that agree in their light, in their velocity dispersion at every projected radius, and in all images, arcs and flux ratios, but not in $H_0$. The theorem gives an open interval of values around the first one, not its length. In a separate computed example (Table~\ref{tab:twins}; two of its twins are shown in Figure~\ref{fig:twins}), twins of one ordinary galaxy reach $0.92$ and $1.06$ times its $H_0$ with $|\beta|\le0.22$; positivity is tested numerically there. Here $\beta=1-\sigma_t^2/\sigma_r^2$ is the orbital anisotropy, and $\sigma_t^2$ and $\sigma_r^2$ are the mean square velocities of the stars in one tangential and in the radial direction. Proposition~\ref{prop:moments} shows that for every finite number of velocity moments, and finitely many images, there are galaxies in which some freedom in $H_0$ remains.
\item \emph{An exact formula says what is missing.} For a spherical lens in any external convergence and shear, Theorem~\ref{thm:direct} gives the delay between two images away from the centre as a known multiple of the distance to the lens times the sum of two terms. The first contains only the image positions, the starlight and the dispersion map. The second is linear in the pressure anisotropy, the difference of the radial and the tangential pressure of the stars. No mass profile enters, and only stars outside the inner image count. Theorem~\ref{thm:sweet} says when the effect of a constant $\beta$ cancels. Real galaxies are not spheres: for a flattened mock galaxy seen from a random direction, the root-mean-square error is about $4$ to $13$ per cent, depending on its shape and size, if its observed shape is used (Section~\ref{sec:flattened}).
\item \emph{A stated limit on the orbits gives a range.} If $|\beta|\le b<1$, then, under conditions on the light and the map that are stated in Section~\ref{sec:intervals}, the extreme delays among all solutions of the Jeans equation are attained, and a duality theorem bounds them to any accuracy (Theorem~\ref{thm:interval}, Table~\ref{tab:intervals}). Section~\ref{sec:data} applies a version of this method to RXJ1131$-$1231.
\item \emph{Mass can be bounded for lenses of any shape.} Without an outer field, that is, without external convergence and shear, no lens of given mass, wherever that mass lies, magnifies a uniform disc, all its images counted, more than a uniform sheet of the right size does (Theorem~\ref{thm:ceiling}). For a ring of any shape, the outline and the source radius bound the mass, up to the tide of the mass outside (Theorem~\ref{thm:ring}). For a sheared image near a minimum of the arrival time, Theorem~\ref{thm:shear} bounds the brightening by a clump of mass, if all images together, with their holes filled, are connected and contain the clump.
\end{enumerate}

\paragraph{Earlier work.} That many mass profiles fit one dispersion profile if the orbits are free has been known since the work on the centre of M87~\cite{binney1982,dejonghe1992}, and for a single aperture it is well known that a hidden mass sheet can be traded against the orbits~\cite{birrer2020}. A core in the dark halo acts as an approximate mass sheet. It could by itself bring the lensing value of $H_0$ to the early-Universe one, and present stellar kinematics can probably not exclude it~\cite{blum2020}. The choice of the anisotropy model is among the largest systematic errors of the dispersions in time-delay lenses~\cite{fores2026}. Spatially resolved kinematics is expected to remove most of this freedom from lenses. Forecasts with mock data limit the error of the distances to about four per cent per lens. They allow the anisotropy to vary with radius through a function with two parameters, and conclude that the orbits have limited power to compensate a mass sheet~\cite{yildirim2023}. Fits to ten simulated galaxies give a mean bias of $H_0$ below one per cent for three forms of the anisotropy, a constant among them, with a scatter of about five per cent, and a bias of $11.5$ per cent for a fourth form~\cite{verma2026}. The latest analyses of the time-delay lenses take an anisotropy that is constant with radius, because models of nearby ellipticals find it nearly constant~\cite{tdcosmo2025,tdcosmo2026}; the second of them also cites the test on ten simulated galaxies in support. Such tests show how simulated galaxies behave. They do not show what the data of a lens can tell, and how much of a result comes from the assumed form has remained open.

The formula of Theorem~\ref{thm:direct} joins two known steps, an expression for the delay in terms of deflections~\cite{wucknitz2002} and the relation between force and anisotropy that follows from the Jeans equation~\cite{wolf2010}. That a delay and a dispersion together give the distance to the lens is also known~\cite{paraficz2009,jee2015}. In the twins of Theorem~\ref{thm:twins} the orbits hide the change of mass exactly, not approximately. Apart from positivity at finite radii, the orbits can hide a change of mass from the dispersion map if it respects the scalar virial theorem, and this is known~\cite{dejonghe1992}. New here are galaxies with positive distribution functions that satisfy this condition and keep all images by the mass-sheet transformation, and the size of the effect on $H_0$. For circularly symmetric lenses a larger family of transformations keeps all images~\cite{schneider2014}; we do not use it, so the true freedom may be larger.

\paragraph{Outline.} Section~\ref{sec:idea} explains the ideas of the proofs. Section~\ref{sec:setting} describes the setting, Section~\ref{sec:direct} derives the formula for the delay, and Section~\ref{sec:twins} constructs the twins. Section~\ref{sec:intervals} bounds the delay when the anisotropy is known only up to a limit. Section~\ref{sec:flattened} tests the formula on flattened and rotating model galaxies. Section~\ref{sec:ceiling} gives bounds on lensing mass that need no mass profile, and Section~\ref{sec:data} applies the method of intervals to RXJ1131$-$1231.

\section{Idea of the proofs}\label{sec:idea}

\paragraph{The formula.} The starting point is a known expression for the delay between two images in terms of deflections and potentials~\cite{wucknitz2002}. Read geometrically, it is the error of the trapezoid rule, applied to the deflection along the straight line between the images (Lemma~\ref{lem:trap}). A uniform sheet and an external shear are integrated exactly by that rule, so they drop out, and only the deflection of the galaxy itself is left. For a spherical galaxy the deflection is an integral over the gravitational force, and the force follows from the observed stellar dispersions once the orbits are known. The result is a formula for the delay (Theorem~\ref{thm:direct}). If the orbits are known and the delay is not zero, it gives the distance to the lens from observed quantities, and hence the Hubble constant in a flat universe with a cosmological constant and known matter density. The orbital anisotropy enters through one exact term.

\paragraph{The twins.} A mass-sheet transformation multiplies all delays by one factor $\lambda$ and keeps all images and flux ratios, but it changes the force on the stars. This change stays hidden from the dispersion map if the anisotropy of the orbits changes with it in one definite way, which the Jeans equation prescribes. The pressures can then stay positive at large radius only if one weighted integral of the change of the force vanishes, which is the scalar virial theorem. We therefore let the change be a mass sheet where the images lie, and use the freedom further out to satisfy this condition and to keep the central potential. The distribution functions follow by Abel inversion, and for $\lambda$ near $1$ they stay positive. For more velocity moments we use a theorem of an earlier paper of ours~\cite{predecessor2026}. Near a Plummer sphere it reduces equal moments at every radius, up to a given order, to finitely many conditions on the force. With finitely many images all conditions together are then finite in number, while the force can be varied in infinitely many directions. Near a suitable galaxy the inverse function theorem keeps the moments, the images and the fluxes and scales the delays.

\paragraph{The intervals.} The pressures of the stars and the delay depend linearly on the mass profile, up to constants. The problem is therefore a linear program over nondecreasing functions, with two constraints at every radius. A limit on $\beta$ bounds the pressures, and with them the mass at every radius. By Helly's theorem the admissible profiles then form a compact set, so the extremes are attained and finitely many constraints come as close to them as we like. Duality turns every choice of weights on these constraints into a rigorous bound.

\paragraph{The magnification ceiling.} A little extra mass at the centre of the source, and a multiplication of the convergence by a constant, reduce the claim to a simpler one, for every lens: the set where the outward deflection is at least the distance from the centre has at most the area $\pi\theta_M^2$. A ray from the centre can leave this set and enter it again further out, and mass in the gap raises the deflection beyond it at little cost. We put a grid in the logarithm of the distance and in the direction on the plane, and let a random walk move on the cells outside the set. Whenever it would step into the set from the side or from above, it falls through it towards the centre. The probability that this walk escapes outward serves as a test function for the lens potential. In the limit the walk disappears, and an inequality between area and mass is left. The bounds for rings and for sheared images come from averages of the deflection over the outline: with the equilibrium measure of the image in the first case, and with a conformal map, Parseval's identity and the area theorem in the second.

\section{Setting, and the delay as a trapezoid error}\label{sec:setting}

We work with one thin lens plane and small angles. Let $\psi$ be the lensing potential of the galaxy and $\bal=\nabla\psi$. The environment contributes a quadratic potential $\tfrac12\bth\cdot E\bth$, where $E$ is an unknown symmetric $2\times2$ matrix that contains an external convergence and an external shear. A source at $\bbe$ has images at the solutions of
\begin{equation}\label{eq:lens}
  \bbe = M\bth-\bal(\bth),\qquad M=I-E ,
\end{equation}
the stationary points of the Fermat potential $\phi(\bth)=\tfrac12|\bth-\bbe|^2-\tfrac12\bth\cdot E\bth-\psi(\bth)$. The delay between two images is
\begin{equation}\label{eq:delay}
  t_i-t_j=\frac{1+\zd}{c}\,\frac{\Dd\Ds}{\Dds}\,\bigl(\phi(\bth_i)-\phi(\bth_j)\bigr).
\end{equation}
We call $\phi(\bth_i)-\phi(\bth_j)$ a Fermat difference. Here $c$ is the speed of light, $\zd$ is the redshift of the lens, and $\Dd$, $\Ds$ and $\Dds$ are the angular diameter distances to the lens, to the source, and from the lens to the source.

\begin{lemma}[Trapezoid identity]\label{lem:trap}
Let $\psi$ be differentiable at two images $\bth_i,\bth_j$ of the same source point. Then, for every symmetric $E$ and every $\bbe$,
\begin{equation}\label{eq:trap}
  \phi(\bth_i)-\phi(\bth_j)=\tfrac12(\bth_i-\bth_j)\cdot\bigl(\bal(\bth_i)+\bal(\bth_j)\bigr)-\bigl(\psi(\bth_i)-\psi(\bth_j)\bigr).
\end{equation}
\end{lemma}

\begin{proof}
Write $\bal_i=\bal(\bth_i)$ and $\psi_i=\psi(\bth_i)$. Since $\phi(\bth)-\tfrac12|\bbe|^2=\tfrac12\bth\cdot M\bth-\bth\cdot\bbe-\psi(\bth)$ and $M\bth_i-\bbe=\bal_i$,
\[
  \phi(\bth_i)-\tfrac12|\bbe|^2=\tfrac12\bth_i\cdot\bal_i-\tfrac12\bth_i\cdot\bbe-\psi_i .
\]
Because $M$ is symmetric, $\bth_j\cdot(\bbe+\bal_i)=\bth_j\cdot M\bth_i=\bth_i\cdot M\bth_j=\bth_i\cdot(\bbe+\bal_j)$, so $(\bth_i-\bth_j)\cdot\bbe=\bth_j\cdot\bal_i-\bth_i\cdot\bal_j$. Subtracting the first relation for $i$ and $j$ and inserting the second gives \eqref{eq:trap}.
\end{proof}

With the full deflection and potential in place of those of the galaxy, \eqref{eq:trap} is equivalent to Eq.~(15) of Wucknitz~\cite{wucknitz2002}. The point used here is that the quadratic potential of the environment contributes nothing to it.

If $\psi$ is smooth on the segment from $\bth_j$ to $\bth_i$, of length $h$, and $f$ is its derivative along the segment, then \eqref{eq:trap} reads
\[
  \phi(\bth_i)-\phi(\bth_j)=\tfrac h2\bigl(f(0)+f(h)\bigr)-\int_0^h f\dd s=\tfrac12\int_0^h s(h-s)f''(s)\dd s .
\]
Only third derivatives of the potential of the galaxy contribute.

\section{The Hubble constant from observed quantities}\label{sec:direct}

The galaxy is now spherical and steady. Its stars have number density $\nu(r)$ and pressures $P=\nu\sigma_r^2$ and $T=\nu\sigma_t^2$, where $\sigma_r^2$ and $\sigma_t^2$ are the mean square velocities in the radial and in one tangential direction. Ordered motion, if there is any, is included in them. Put $D=P-T$. We measure radii as angles, $r=\Dd x$, and write the gravitational force as $g(r)=G(x)/\Dd$, so that $G$ has the units of a squared velocity. The Jeans equation is
\begin{equation}\label{eq:jeans}
  P'(x)+\frac{2D(x)}{x}=-\nu(x)G(x).
\end{equation}
The observed second moment of the line-of-sight velocity, weighted with the surface brightness, is up to a constant factor
\begin{equation}\label{eq:map}
  Z(p)=2\int_p^\infty\Bigl(P-\frac{p^2}{x^2}D\Bigr)\frac{x\dd x}{\sqrt{x^2-p^2}} .
\end{equation}

The mean square velocity along the line of sight, as a function of the projected radius $p$, is what we call the dispersion map; ordered motion is included in it. Together with the light it gives $Z$.

\smallskip\noindent\textbf{Assumptions (A).} $\nu>0$ and $P,T\ge0$ are $C^1$ on $(0,\infty)$; $xP$, $D$ and $x\Piso'$ are integrable at infinity, where $\Piso$ is defined in \eqref{eq:piso}; $x^3D\to0$ as $x\to0$.

\begin{lemma}[Orbit term; Wolf et al.~\cite{wolf2010}]\label{lem:orbit}
Under (A), the function
\begin{equation}\label{eq:piso}
  \Piso(x)=P(x)-D(x)+\int_x^\infty\frac{D(y)}{y}\dd y
\end{equation}
is determined by $Z$, namely by the Abel inversion $\Piso(x)=-\frac1\pi\int_x^\infty Z'(p)\,(p^2-x^2)^{-1/2}\dd p$. With $\Giso=-\Piso'/\nu$,
\begin{equation}\label{eq:orbit}
  \nu\,(G-\Giso)=-\frac{1}{x^3}\frac{\mathrm d}{\mathrm dx}\bigl(x^3D\bigr).
\end{equation}
\end{lemma}

\begin{proof}
Let $\mathcal A[f](p)=\int_p^\infty f(x)\,x\,(x^2-p^2)^{-1/2}\dd x$ and $H(x)=\int_x^\infty D(y)/y\dd y$. Integration by parts gives $\int_p^\infty \frac{D}{x^2}\,x\sqrt{x^2-p^2}\dd x=\mathcal A[H](p)$; the boundary term vanishes because $x|H(x)|\le\int_x^\infty|D|\dd y\to0$. Since $x\sqrt{x^2-p^2}=x(x^2-p^2)/\sqrt{x^2-p^2}$, this says $p^2\mathcal A[D/x^2]=\mathcal A[D]-\mathcal A[H]$. Hence $Z=2\mathcal A[P-D+H]=2\mathcal A[\Piso]$. Since $\Piso\to0$ and $x\Piso'$ is integrable at infinity, $Z'(p)=2p\int_p^\infty\Piso'(y)\,(y^2-p^2)^{-1/2}\dd y$. Insert this in the inversion formula and exchange the integrals. With $\int_x^yp\,(y^2-p^2)^{-1/2}(p^2-x^2)^{-1/2}\dd p=\frac\pi2$ the right side is $-\int_x^\infty\Piso'\dd y=\Piso(x)$. From $\Piso'=P'-D'-D/x$ and \eqref{eq:jeans}, $\nu G=-\Piso'-D'-3D/x$, which is \eqref{eq:orbit}.
\end{proof}

Equation \eqref{eq:orbit} is equivalent to Eq.~(20) of Wolf et al.~\cite{wolf2010}. If $\Piso$ is positive and $x^2\Giso$ is nonnegative and nondecreasing, $\Piso$ is the pressure of a galaxy with isotropic orbits, in the sense of the Jeans equation, with the same light and the same dispersion map. For some orbits these conditions fail, and $\Piso$ may even be negative; the formulas below do not need them.

For two images away from the centre, with $\theta_i=|\bth_i|>0$ and $\theta_j=|\bth_j|>0$, and for $x>0$ let
\begin{equation}\label{eq:kernel}
  k_{ij}(x)=\frac{\bth_i\cdot(\bth_i-\bth_j)}{2\sqrt{x^2-\theta_i^2}}+\frac{\bth_j\cdot(\bth_i-\bth_j)}{2\sqrt{x^2-\theta_j^2}}+\sqrt{x^2-\theta_i^2}-\sqrt{x^2-\theta_j^2},
\end{equation}
where a term is set to zero when the argument of its root is not positive. The terms of order $1/x$ cancel, so $k_{ij}=O(x^{-3})$ at infinity.

\begin{theorem}[Direct formula]\label{thm:direct}
Assume (A), let $G$ be continuous on $(0,\infty)$ with $G=O(1/x)$ at infinity, let $x^{-3}\Giso$ be integrable at infinity, and let the galaxy lie in any external convergence and shear. Then, for every pair of images with $\theta_i,\theta_j>0$,
\begin{equation}\label{eq:direct}
  t_i-t_j=\frac{4(1+\zd)\Dd}{c^3}\left[\int_0^\infty k_{ij}\,\Giso\dd x-\int_0^\infty\frac{k_{ij}}{x^3\nu}\,\frac{\mathrm d(x^3D)}{\mathrm dx}\dd x\right].
\end{equation}
The first integral contains only the image positions, the starlight and the dispersion map. The second is linear in $D$. Neither the external field nor $\Ds/\Dds$ enters.
\end{theorem}

\begin{proof}
A spherical mass deflects by $\bal(\bth)=C\,\bth\int_\theta^\infty G(x)(x^2-\theta^2)^{-1/2}\dd x$ with $C=\frac{4}{c^2}\frac{\Dds}{\Ds}$, and $\psi(\bth_i)-\psi(\bth_j)=-C\int_0^\infty G(x)\bigl(\sqrt{x^2-\theta_i^2}-\sqrt{x^2-\theta_j^2}\bigr)\dd x$ with the same convention for the roots. Lemma~\ref{lem:trap} gives $\phi(\bth_i)-\phi(\bth_j)=C\int_0^\infty k_{ij}G\dd x$. Insert this in \eqref{eq:delay} and use Lemma~\ref{lem:orbit}.
\end{proof}

In a flat universe with a cosmological constant and a given matter density, the lens redshift fixes $H_0\Dd/c$. So \eqref{eq:direct} gives $H_0$ if the orbits, and with them $D$, are known and the delay is not zero. (For two images at the same distance from the centre $k_{ij}=0$, and the delay vanishes whatever $\Dd$ is.) It is enough to know $\beta(x)<1$ outside the inner image: by \eqref{eq:piso}, $T=P-D$ solves the linear equation $T(x)+\int_x^\infty\frac{\beta}{1-\beta}\,T\frac{\dd y}{y}=\Piso(x)$, and $D=\beta T/(1-\beta)$. That the combination of a delay and a dispersion measures $\Dd$, and that an external convergence does not affect it, was found with explicit mass models~\cite{paraficz2009,jee2015}.

Earlier work found that an external shear does change the delay~\cite{witt2000,wucknitz2002}. There is no contradiction. Those studies hold the images fixed and let the lens equation adjust the galaxy, so the galaxy changes with the shear. Here the force of the galaxy is taken from its stars, and no shear is left to correct for.

The kernel $k_{ij}$ has inverse square roots at the image radii. The orbit term can therefore not be written as an ordinary integral of $D$ alone: it responds to the change of the anisotropy with radius near the images.

\paragraph{Which data the formula needs.} The kernel $k_{ij}$ vanishes inside the inner of the two images, and $\Piso(x)$ depends on the dispersion map only at projected radii $p\ge x$. The delay is therefore fixed by the stars \emph{outside} the inner image, out to the radius where $k_{ij}\sim x^{-3}$ has died away. Dispersions inside the inner image do not enter. The maps of the lens in Section~\ref{sec:data} end about there.

\begin{corollary}[Consistency of a quad]\label{cor:quad}
Under the hypotheses of Theorem~\ref{thm:direct}, if the stellar orbits are isotropic, the ratio of $t_i-t_j$ to $\int k_{ij}\Giso\dd x$ is the same for all pairs of off-centre images of one source for which the integral is not zero. A significant difference shows that the orbits are not isotropic, or the galaxy is not a steady sphere, or its surroundings are more than a constant convergence and shear, whatever the values of these.
\end{corollary}

In twelve mock quads, lenses with four bright images, this test reacted far more strongly to a local bump of the anisotropy $\beta=D/P$ near the images than to a constant anisotropy. Take the value of $H_0$ that each pair gives if the orbits are taken as isotropic; it is proportional to the inverse of the ratio in Corollary~\ref{cor:quad}. The largest and the smallest of the six values of one quad differ by $0.6$ to $3.5$ per cent of the true $H_0$ for a constant $\beta=\pm0.3$, and by $95$ to $151$ per cent for a local bump of $0.4$ at the image radii. (They combine four light profiles, Hernquist, Plummer, de Vaucouleurs and one with a cusp $x^{-1.5}$, of half-light radius $1$, $0.8$, $1.2$ and $1.5\,\theta_E$, with three mass profiles, isothermal, a density that falls as $r^{-2.2}$, and Hernquist stars of scale $0.5\,\theta_E$ in a Navarro--Frenk--White halo of scale radius $6\,\theta_E$ that give $78$ per cent of the deflection at $\theta_E$, with one source position, an external convergence of $0.07$ and a shear of $0.094$. The bump is a Gaussian in $\ln x$ of width $0.2$, centred on the Einstein angle $\theta_E$.) The test cannot find the twins of Section~\ref{sec:twins}. They pass it exactly, because all their delays are multiplied by the same factor.

\begin{theorem}[Constant anisotropy]\label{thm:sweet}
Under the hypotheses of Theorem~\ref{thm:direct} let $P>0$ and $D=\beta P$ with a constant $\beta<1$, $\beta\ne0$, and put $\sigma_r^2=P/\nu$ and $\gamma_P=-\mathrm d\ln P/\mathrm d\ln x$. The orbit term inside the brackets of \eqref{eq:direct} is
\begin{equation}\label{eq:sweet}
  -\beta\int_0^\infty k_{ij}(x)\,\frac{\sigma_r^2(x)}{x}\,\bigl(3-\gamma_P(x)\bigr)\dd x .
\end{equation}
It vanishes exactly when the integral does.
\end{theorem}

\begin{proof}
Insert $D=\beta P$ in $\frac{1}{x^3\nu}\frac{\mathrm d}{\mathrm dx}(x^3D)$.
\end{proof}

Wolf et al.~\cite{wolf2010} found that the mass inside the radius where $\gamma_P=3$ hardly depends on a constant anisotropy, and Jee et al.~\cite[Section~5.2]{jee2015} use a similar radius to reduce the effect of the anisotropy on $\Dd$. Equation \eqref{eq:sweet} is the corresponding statement for a time delay, with that condition weighted by the kernel $k_{ij}$. Figure~\ref{fig:sweet} shows the size of the error. Here and in Section~\ref{sec:intervals} we prescribe the radii of two opposite images. A suitable external convergence, which \eqref{eq:direct} does not contain, always makes them images of one source. For $\beta=\pm0.2$ the error is a few per cent for most sizes and changes sign at a certain size of the galaxy. That size depends on the profiles. We tried de Vaucouleurs light with four masses: isothermal ($G\propto1/x$ at all radii), a density that falls as $r^{-2.2}$, and, in two versions, stars that follow the light inside a Navarro--Frenk--White halo of scale radius $6\,\theta_E$, where the stars give $50$ or $78$ per cent of the deflection at $\theta_E$. The fifth combination is Hernquist light with the isothermal mass. For images at $1\pm0.1$ and $1\pm0.3$ Einstein angles, the size $R_{\mathrm{eff}}/\theta_E$ with zero error, where $R_{\mathrm{eff}}$ is the projected half-light radius, lies between $0.59$ and $1.05$ in these five combinations. (For the de Vaucouleurs light we use the approximation $\nu\propto x^{-0.851}\exp(-7.669\,x^{1/4})$, with $x$ in units of $R_{\mathrm{eff}}$.) The size with zero error is thus a property of the individual lens, not a universal number. The 2025 compilation of the TDCOSMO collaboration~\cite{tdcosmo2025} gives sizes and Einstein angles for $23$ lenses. With these sizes, de Vaucouleurs light and images at $1.3$ and $0.7$ Einstein angles, a constant $\beta=\pm0.2$ changes $H_0$ by at most $5.8$ per cent in the isothermal potential, and by at most $8.8$ per cent if stars and halo each give half of the deflection at $\theta_E$.

\begin{figure}[t]
\centering
\includegraphics[width=0.82\textwidth]{sweet_spot.pdf}
\caption{Error of $H_0$ (inferred minus true, divided by the true value) if a constant anisotropy $\beta=\pm0.2$ is ignored, for three combinations of light and mass and images at $1.3$ and $0.7$ Einstein angles. In the second one, stars that follow the light and a Navarro--Frenk--White halo of scale radius $6\,\theta_E$ each give half of the deflection at the Einstein angle. Marks at the bottom: $R_{\mathrm{eff}}/\theta_E$ of observed lenses.}
\label{fig:sweet}
\end{figure}

\section{Perfect images and dispersions do not fix the Hubble constant}\label{sec:twins}

By \eqref{eq:orbit}, a change $\delta G$ of the force is hidden from the dispersion map if $D$ changes by
\[
  \delta D(x)=-\frac1{x^3}\int_0^x y^3\,\nu\,\delta G\dd y .
\]
The pressures must stay positive, and at large radius this leaves one condition. If $x^3D$ tends to a constant $c$ there, then by \eqref{eq:piso} the pressures $P$ and $T$ approach $\Piso+\frac23cx^{-3}$ and $\Piso-\frac13cx^{-3}$. Where $x^3\Piso\to0$, as for all galaxies in this paper, one of them becomes negative unless $c=0$; this argument is due to Dejonghe and Merritt~\cite[Section~3.1]{dejonghe1992}. For two galaxies with the same light and the same map this means
\begin{equation}\label{eq:virial}
  \int_0^\infty x^3\,\nu\,\delta G\dd x=0 .
\end{equation}
This is the scalar virial theorem for the stars, which holds for any anisotropy~\cite[Section~2.1]{wolf2010}. Apart from positivity at finite radii, a perfect dispersion map therefore fixes a single number of the mass distribution, its virial integral. The next theorem restores positivity.

We set $\Dd=1$ and the constant of gravity to $1$ in this section, so that $4\pi x^2\rho=(x^2G)'$, and write $\Psi(x)=\int_x^\infty G$ for the relative potential and $E=\Psi-v^2/2$ for the binding energy. A function is called smooth in $x^2$ if it is a $C^\infty$ function of $x^2$ on $[0,\infty)$.

\smallskip\noindent\textbf{Assumptions (H) on the first galaxy,} which has the subscript $0$.
(H1) $G_0/x$ is positive and smooth in $x^2$, the total density $\rho_0$ is positive and smooth in $x^2$, and $\Psi_0$ is finite.
(H2) The stars have an isotropic distribution $f_0(E)$, continuous, positive for $E>0$ and zero for $E\le0$. Their density is a smooth function $n_0(\Psi_0)$ on a neighbourhood of $(0,\Psi_0(0)]$, and $x^4\nu\to0$ at infinity.
(H3) The isotropic distribution of the total mass is at least $(1+\eta)f_0$ for some $\eta>0$, where $f_0$ is normalized to the mass in stars.

A Plummer sphere in which the stars are a fixed fraction of the mass is an example.

\begin{theorem}[Twin galaxies]\label{thm:twins}
Let a galaxy with (H), without an external field, lens a compact source so that all images lie in $|\bth|<R_1$, and let $R_2>R_1$ be large enough. There is $t_0>0$ such that for every $\lambda$ with $|\lambda-1|<t_0$ a second steady spherical galaxy exists with the following properties.
\begin{enumerate}
\item It has the same light $\nu(x)$ and the same line-of-sight dispersion at every projected radius.
\item Its deflection is $\lambda\bal_0(\bth)+(1-\lambda)\bth$ for all $|\bth|\le R_1$.
\item Its force and density agree with those of the first galaxy beyond $R_2$.
\item Its density is positive, and so are its distributions of stars and of dark matter.
\end{enumerate}
With the source plane rescaled by $\lambda$, all images and arcs and all flux ratios of nondegenerate images are the same, no image is added, and every Fermat difference is multiplied by $\lambda$. For the same measured delays, if they are not all zero, the two galaxies give values of $H_0$ in the ratio $\lambda$.
\end{theorem}

\begin{proof}
Put $t=\lambda-1$ and $C=\frac{4}{c^2}\frac{\Dds}{\Ds}$.

\emph{Step 1, force.} The function $u(\theta)=\alpha_0(\theta)/\theta-1$ is smooth in $\theta^2$, because for every $a>0$ the force inside $a$ and the force outside $a$ both contribute smooth functions of $\theta^2$ on $\theta<a$. Choose $U$ smooth in $\theta^2$ with $U=u$ for $\theta\le R_1$ and $U=0$ for $\theta\ge R_2$, add a function $e\in C_c^\infty(R_1,R_2)$, and put $W=U+e$. Then
\[
  \frac{h(x)}{x}=-\frac{2}{\pi C}\int_x^\infty\frac{W'(\theta)\dd\theta}{\sqrt{\theta^2-x^2}}
\]
is smooth in $x^2$, vanishes for $x\ge R_2$, and has the deflection $C\theta\int_\theta^\infty h\,(x^2-\theta^2)^{-1/2}\dd x=\theta W(\theta)$. The force $G=G_0+th$ therefore has properties 2 and 3.

\emph{Step 2, virial condition and central potential.} Exchanging the integrals and integrating by parts,
\[
  \int_0^\infty x^3\nu h\dd x=\frac{2}{\pi C}\int_0^\infty W(\theta)J'(\theta)\dd\theta,\qquad
  \int_0^\infty h\dd x=\frac{2}{\pi C}\int_0^\infty W(\theta)\dd\theta,
\]
with $J(\theta)=\int_0^{\pi/2}(\theta\sin a)^4\,\nu(\theta\sin a)\dd a$. $J$ is positive and tends to zero at infinity by (H2). It is therefore not a linear function on $(R_1,R_2)$ if $R_2$ is large enough, so $J'$ is not constant there, and $e$ can be chosen so that both integrals vanish. The first gives \eqref{eq:virial}, the second $\Psi(0)=\Psi_0(0)$.

\emph{Step 3, density.} The change of the density is $t$ times a smooth function supported in $x\le R_2$, where $\rho_0$ has a positive minimum. So $\rho>0$ for small $|t|$.

\emph{Step 4, pressures.} Let $D=-tx^{-3}\int_0^x y^3\nu h\dd y$. The integrand is $y^4$ times a function smooth in $y^2$, so $D=t\,x^2d(x)$ with $d$ smooth in $x^2$, and $d=0$ for $x\ge R_2$ by Step 2. With $T=\Piso-\int_x^\infty D/y\dd y$ and $P=T+D$, the Jeans equation holds with the force $G$, and the dispersion map is that of the first galaxy by Lemma~\ref{lem:orbit}. This is property 1.

\emph{Step 5, stars.} We look for a distribution $f=F_0(E)+L^2F_1(E)$, where $L$ is the angular momentum. With $I_q[F](y)=\int_0^y(y-E)^qF(E)\dd E$ and $a_0=4\sqrt2\,\pi$, integration over velocities gives, at $y=\Psi(x)$,
\[
  \nu=a_0I_{1/2}[F_0]+\tfrac43a_0x^2I_{3/2}[F_1],\qquad D=-\tfrac{8}{15}a_0x^2I_{5/2}[F_1].
\]
The second equation reads $I_{5/2}[F_1]=-\frac{15t}{8a_0}\,d$. As a function of $y$ the right side is smooth up to $y=\Psi(0)=\Psi_0(0)$ and vanishes for $y\le\Psi_0(R_2)$. Abel inversion gives $F_1=t\tilde F_1$, with $\tilde F_1$ continuous, bounded uniformly in $t$, and zero for $E\le\Psi_0(R_2)$. Since $\frac{\mathrm d}{\mathrm dy}I_{5/2}=\frac52I_{3/2}$, the first equation becomes $a_0I_{1/2}[F_0]=\nu+x^2\frac{\mathrm d}{\mathrm dy}(D/x^2)$, and Eddington's inversion gives $F_0=f_0+t\tilde F_0$ with $\tilde F_0$ of the same kind as $\tilde F_1$. This $f$ has the density $\nu$ and the anisotropy $D$. It solves the Jeans equation, and its pressure vanishes at infinity, so its pressures are those of Step 4.

\emph{Step 6, positivity.} For $0<E\le\Psi_0(R_2)$ we have $f=f_0>0$. For larger $E$ the orbit stays inside $R_2$, so $L$ is bounded, and $f_0$ has a positive minimum on this closed range of energies. Hence $f>0$ for small $|t|$. Only the density of the dark matter is prescribed, and we give it isotropic orbits. Its distribution is then the isotropic distribution of the total mass minus the isotropic distribution that belongs to the density $\nu$ in the new potential. For $t=0$ these are the two distributions compared in (H3). By (H1), $\mathrm d\Psi_0/\mathrm d(x^2)=-G_0/(2x)$ is bounded away from zero on every bounded range of radii, so $\rho_0$ is a smooth function of $\Psi_0$ up to $\Psi_0(0)$, and the same holds for the new galaxy when $|t|$ is small. Each of them changes by $t$ times a bounded function of $E$ that is zero for $E\le\Psi_0(R_2)$, so their difference stays positive for small $|t|$. Assumption (H3) serves only this purpose. Without it, any positive density of dark matter can be carried by circular orbits, whose distribution is singular, and it is enough that the total density exceeds that of the stars.

\emph{Step 7, images.} Within $R_1$ the new source position is $\bth-\bal=\lambda(\bth-\bal_0)$, so $\bth$ is an image of $\lambda\bbe$ exactly if it was an image of $\bbe$. The Jacobian matrix is multiplied by $\lambda$ and its determinant by $\lambda^2$, and flux ratios are unchanged. For $|\bth|\ge R_1$ the first map does not reach the source. The source is compact and $|\bth-\bal_0|\to\infty$, so there is a positive margin, and it survives for small $|t|$. By Lemma~\ref{lem:trap}, whose right side vanishes for the deflection $\bth$, every Fermat difference is multiplied by $\lambda$.
\end{proof}

If the first lens has an external field with the matrix $E$ of \eqref{eq:lens} and $I-E$ is invertible, the twin with the matrix $\lambda E$ shows the same images, since $(I-\lambda E)\bth-\lambda\bal_0-(1-\lambda)\bth=\lambda\bigl((I-E)\bth-\bal_0\bigr)$. The field of neither lens is observed.

The theorem is local. It gives an open interval around the starting value but not its length. An explicit example shows that the interval is not small.

\paragraph{Twins of an ordinary galaxy.} The first galaxy has Hernquist stars of scale $0.65$ in a Hernquist halo of scale $3$ and eight times their mass, with lengths in units of $\theta_E$ and masses in units of $\theta_E^2$ as in Section~\ref{sec:ceiling}. The deflection at $\theta_E$ is $\theta_E$, which makes the two masses $0.756$ and $6.05$ (rounded). The effective radius is $1.18\,\theta_E$, two thirds of the projected mass inside $\theta_E$ is dark, and the stellar orbits are isotropic. The two bright images lie at $1.2$ and $0.787$; a faint third one lies near the centre. The total density of the twin is
\[
  \rho_\lambda=\lambda\rho_0+(1-\lambda)\rho_S ,
\]
where $\rho_S$ is a combination of eleven broad halos that projects exactly to a uniform sheet of critical density inside $1.3\,\theta_E$, and so over all images. Each halo is proportional to $\int_{1.3}^\infty w_q(B)\,(B^2-x^2)_+^{-1/2}\dd B$, where $w_q(B)\dd B$ is the beta distribution with parameters $7$ and $5$ in the variable $(B^2-1.3^2)/(B^2+q^2)$, and $q$ takes the eleven values $0.3$, $0.45$, $0.7$, $1$, $1.5$, $2.2$, $3.3$, $5$, $8$, $12$ and $20$. This is the construction of Theorem~\ref{thm:twins} with explicit halos. The theorem itself does not cover this galaxy, because a density with a central cusp is not smooth in $x^2$, the light falls only as $x^{-4}$, and the twin differs from the first galaxy at large radii and in total mass. 

The positivity of the distribution functions is therefore checked separately. At the two ends of the energy range it follows from the power laws of light and force. For $E\to0$ the distribution of the stars is a positive constant times $E^{5/2}$, with the factor $1+\frac72\delta$ on radial and $1-4\delta$ on circular orbits, where $\delta$ is the total mass of the twin minus that of the first galaxy, divided by that of the twin, here at most $0.056$ in absolute value. Near the centre it is a positive constant times $(\Psi(0)-E)^{-5/2}$, with the factors $\frac12(2+\lambda)$ and $\frac1{12}(41\lambda-23)$. In between, the distributions of the stars and of the dark matter were computed at $12\,998$ energies between $10^{-5}\Psi(0)$ and $(1-10^{-5})\Psi(0)$, for the stars on radial and on circular orbits, between which $f$ is linear in $L^2$, with radii from $10^{-8}$ to $10^{10}\,\theta_E$, so that every circular orbit is included. All values are positive. Divided by those of the first galaxy at the same $E/\Psi(0)$, they are never below $0.35$ for the stars and $0.20$ for the dark matter, and from one energy to the next this ratio changes by at most $1.1$ per cent. For the dark matter its limits at the two ends of the energy range follow from the power laws as well. Over the six rows of Table~\ref{tab:twins} they lie between $0.74$ and $1.32$ for $E\to0$ and between $0.68$ and $1.43$ for $E\to\Psi(0)$. This is a numerical test with a wide margin, not a proof for every energy. 

The stars of the twin are the same as those of the first galaxy, in light and in mass; the dark halo takes the whole change. This holds at equal distance. If the two galaxies are to have the same measured delays, their distances differ by the factor $1/\lambda$. Mass scales with the distance and luminosity with its square, so an observer finds for the stars of the twin a mass-to-light ratio that is $\lambda$ times that of the first galaxy. This difference, at most ten per cent in Table~\ref{tab:twins}, is much smaller than the one between common choices of the stellar mass function, which is close to a factor of two~\cite{treu2010}. 

For each $\lambda$ the weights of the halos were found by a numerical procedure. A linear program makes the largest value of $|D|/P_0$ at $312$ radii between $0.002$ and $200\,\theta_E$ as small as possible, where $P_0$ is the radial pressure of the first galaxy. Its conditions are that the weights add to one, that the virial integral \eqref{eq:virial} is kept, that the second derivative of the dark density with respect to the potential is positive, which gives the dark halo a positive \emph{isotropic} distribution, that the dark density falls outward, that the total density falls with a slope between $-1$ and about $-4.05$, and that no weight exceeds $30$ in absolute value, a limit that all rows except the last reach. At these radii the second derivative of the dark density must keep the fraction $0.03/\lambda$ of its value without the sheets, that is $2.7$ to $3.3$ per cent, and its slope $10$ per cent; on a grid three times finer the second derivative keeps at least $1$ per cent. The potential in these conditions depends on the weights. It was taken from the round before, beginning with the first galaxy, and after four of the six rounds the largest $|D|/P_0$ no longer changed by more than $10^{-5}$. The virial integral must be kept exactly and over all radii, because any remainder, however small, makes one of the two pressures negative far out. We therefore take from the program only the nine weights between the narrowest and the widest halo. The weights of these two are defined by the two exact equations, sum one and \eqref{eq:virial}. The equations are independent, since the virial integral of the narrowest halo is $1.00$ times that of the first galaxy and that of the widest $2.09$ times. The solution differs from the decimals of the program by less than $10^{-11}$. At large radii $D/P_0$ then tends to $\frac52\delta/(1-\delta)$, which lies between $-0.13$ and $0.15$ in Table~\ref{tab:twins}, and both pressures stay positive. The distribution of the stars is not part of the program; it was computed afterwards. Table~\ref{tab:twins} shows the values that this procedure found. We do not claim that they are the smallest in this family.

\begin{table}[t]
\centering
\caption{Twins of one lens galaxy. All rows agree with the first galaxy in light, in stellar mass, in dispersion at every radius, in all images and arcs inside $1.3\,\theta_E$, and in flux ratios. The delays, and so the inferred $H_0$, are multiplied by $\lambda$. The last column gives the range of the ratio of the dark density to that of the first galaxy. Values $|\beta|<0.001$ are not counted as a change of sign. All distribution functions are positive at the energies tested.}
\label{tab:twins}
\begin{tabular}{cccc}
\toprule
$\lambda$ & anisotropy $\beta(r)$ of the twin & sign changes of $\beta$ & dark density ratio\\
\midrule
0.92 & $-0.22$ to $0.22$ & 1 & 0.50 to 1.49\\
0.94 & $\phantom{-}0.00$ to $0.17$ & 0 & 0.67 to 1.48\\
0.96 & $\phantom{-}0.00$ to $0.11$ & 0 & 0.76 to 1.24\\
1.04 & $-0.13$ to $0.00$ & 0 & 0.78 to 1.15\\
1.06 & $-0.22$ to $0.00$ & 0 & 0.68 to 1.22\\
1.10 & $-0.44$ to $0.18$ & 1 & 0.48 to 1.58\\
\bottomrule
\end{tabular}
\end{table}

At equal distance the two galaxies of a pair differ in the dark halo and in the stellar orbits, and in nothing else. The twins with $\lambda=0.92$ and $1.06$ are $15$ per cent apart in $H_0$ with $|\beta|\le0.22$; those with $0.96$ and $1.04$ are $8$ per cent apart with $|\beta|<0.14$ (Table~\ref{tab:twins}, Figure~\ref{fig:twins}). The first figure exceeds, and the second equals, the difference of about eight per cent between the early-Universe and the local value~\cite{planck2020,riess2022}. 

Anisotropies of this size are measured. For 21 nearby, mostly luminous ellipticals, Gerhard et al.~\cite{gerhard2001} found moderately radial orbits, with a mean $\beta$ between $0$ and $0.35$ in all but two galaxies and an uncertainty of $0.2$ to $0.5$ near the edge of the data. Cappellari et al.~\cite{cappellari2007} found values up to about $0.2$ for slowly rotating galaxies. A recent review~\cite{cappellari2026} finds the profiles of early-type galaxies isotropic to within about $20$ per cent in $\sigma_r/\sigma_t$ between $R_{\mathrm{eff}}/30$ and $R_{\mathrm{eff}}$, typically tangential near the centre and radial further out. It calls the constraints beyond $R_{\mathrm{eff}}$ unreliable, among other reasons because of the degeneracy with the dark halo. All twins between $\lambda=0.92$ and $1.06$ stay within these $20$ per cent at every radius. The two sides of Table~\ref{tab:twins} are not equally typical, however. Between $\lambda=0.94$ and $1.06$, twins with $\lambda<1$ have radial orbits, as most real ellipticals do, and those with $\lambda>1$ have tangential orbits. The comparison that is easiest to defend is that of the isotropic first galaxy with the twin at $\lambda=0.94$, whose $\beta$ runs from about $0$ to $0.17$: they are $6$ per cent apart, and both lie in the measured range. The twin at $\lambda=0.92$ lies $8$ per cent below the first galaxy; its $\beta$ becomes negative beyond four Einstein radii, outside the reach of present data.

The anisotropy need not be contrived. Between $\lambda=0.94$ and $1.06$, which are $13$ per cent apart, $\beta$ keeps one sign, apart from values below $0.001$. By \eqref{eq:orbit}, $x^3D$ is the integral from $0$ to $x$ of $-y\,\nu\,\delta M$, where $\delta M$ is the change of the enclosed mass, and it vanishes at both ends. If $\delta M$ changes sign only once, as for $\lambda=1.04$, $D$ cannot change sign at all: less mass in the inner part then gives radial orbits, more mass tangential ones.

Nor does the freedom need many parameters. Take $\beta=Ay^p$ with $y=x/(1+x/10)$, which is the radial law $Ar^p$ allowed in~\cite{yildirim2023}, levelling off beyond ten Einstein angles, with $|\beta|\le0.25$ inside $30\,\theta_E$ and below $0.29$ beyond. Galaxies with this anisotropy and exactly the dispersion map of the first galaxy still give $H_0$ between $0.970$ and $1.023$ of its value, from the delay between the fixed radii $1.2$ and $0.787$ on opposite sides of the centre, which an external convergence below $10^{-3}$ makes images of one source. These are the extremes of a search over $161\times161$ values with $|A|\le0.6$ and $-1\le p\le1.5$, among the galaxies that meet the following conditions. Their arcs are no longer identical. But for all images between $0.75$ and $1.3\,\theta_E$ the source positions agree with those of a mass-sheet transformation to $0.001\,\theta_E$, about a milliarcsecond. The stars are unchanged, and the dark density is positive and falls outward from $0.01$ to $300\,\theta_E$. A second form, $\beta=b_0+(b_1-b_0)\,x^2/(x^2+R_{\mathrm{eff}}^2)$ with $|\beta|\le0.25$, reaches $1.042$ under the same conditions. These statements rest on the Jeans equation; we did not construct the distribution functions of these galaxies.

\paragraph{Wider pairs.} If the dark matter need not be isotropic and the mass of the stars may change, the range can be wider. For a galaxy with Plummer stars of $R_{\mathrm{eff}}=0.87\,\theta_E$ in a Plummer halo of scale $2.6\,\theta_E$ and about ten times their mass we found twins from $\lambda=0.85$ to $1.12$ with $|\beta|\le0.21$, again with positive distributions of the stars and with densities that fall outward. As in Table~\ref{tab:twins}, the virial condition is kept exactly: it defines one coefficient of the construction. The dark matter of these twins cannot have isotropic orbits, nor a distribution of the form $L\,F(E)$, the simplest one with a constant $\beta=-\frac12$; circular orbits can carry it, as they can any positive density. Their stars weigh $\lambda$ times as much at equal light and equal distance. We quote them to show how far the freedom reaches, not as models of real galaxies.

\paragraph{What the pairs do not show.} The pairs do not show that a published value of $H_0$ is wrong, and they do not say how errors average over a sample. The galaxies are spherical; flattened twins were not studied. We make no claim on their stability. The range in Table~\ref{tab:twins} is what one family of halos reaches, so it is a lower limit on the true range. The agreement of the dispersion maps is an identity in the radius, so it holds as well for the innermost radii that would reveal a central point mass.

What the pairs do show is this. Images and second velocity moments, however precise, can leave a freedom as large as the present disagreement; they do so for the spherical galaxy of Table~\ref{tab:twins}. A value of $H_0$ from these data alone then rests on what is assumed about the orbits.

Only second moments of the velocity agree in this construction. The shapes of the velocity profiles will in general differ, and they carry further information.
How tightly the velocity moments constrain the mass is a question of Dejonghe and Merritt~\cite{dejonghe1992}. They showed that the even moments up to a given order impose finitely many integral conditions on the potential, the lowest of which is the virial theorem, and that fourth moments can narrow the range of masses substantially. The next result shows that for every finite number of moments the gap stays open for some galaxies near a Plummer sphere, at least when finitely many images are observed and not complete arcs.

It rests on a theorem of an earlier paper of ours~\cite[Theorem~1 and its proof]{predecessor2026}, from which we use the following. Fix $K\ge1$, take the isotropic Plummer galaxy with force $G_0$, and consider smooth forces $G$ that are close to $G_0$ and equal to it outside a shell $a_0<x<b_0$ with $a_0>0$. Here and in the proposition below, closeness is measured in the norm of $C^s$ with a fixed $s\ge2K+6$. There is a smooth map $\mathcal E$ from these forces to a space of finite dimension $K(K+1)$ such that forces with equal values of $\mathcal E$ belong to steady galaxies whose distributions depend on $E$ and $L^2$ only, with the same light, the same total mass and the same projected moments $\langle v_{\mathrm{los}}^{2n}\rangle$ for all $n\le K$ at every radius. If the stars carry a sufficiently small share of the mass, which can be the same for all $K$, and $G$ is close enough to $G_0$, how close depending on $K$, the distributions of the stars and of the dark matter are positive, and the total density falls outward. The derivative of each component of $\mathcal E$ has the form $h\mapsto\int e(x)\,h(x)\dd x$ with a kernel $e\in C^1(a_0,b_0)$. Indeed $\mathcal E$ is the end value of a system of ordinary differential equations across the shell. Its linearization has the form $\dot w'=\mathcal M(x)\,\dot w+\boldsymbol b(x)\,h$ with continuously differentiable $\mathcal M$ and $\boldsymbol b$ and zero data at the outer end, so $e$ is a fundamental matrix times $\boldsymbol b$.

\begin{proposition}[Finitely many velocity moments]\label{prop:moments}
Let the isotropic Plummer galaxy with the force $G_0$, whose stars carry a sufficiently small share of the mass, lens, without an external field, a point source off its centre into finitely many images, at least two, all nondegenerate and at distinct radii in $(a_0,b_0)$. For every $K$ and every neighbourhood of $G_0$ there are a force $G_*$ in this neighbourhood, which may depend on $K$, and a smooth family of forces $G_\lambda$ with $G_1=G_*$, for $\lambda$ in an open interval around $1$. Every $G_\lambda$ belongs to a steady galaxy with positive distributions, and for the same source the following holds.
\begin{enumerate}
\item The light, the total mass and the line-of-sight velocity moments of all orders up to $2K+1$ at every radius do not depend on $\lambda$.
\item The positions of the images and their fluxes do not depend on $\lambda$. Their number is that for $G_0$, and their positions are close to those for $G_0$.
\item Every Fermat difference is $\lambda$ times its value for $G_*$, and at least one of them is not zero.
\end{enumerate}
For the same measured delays between all images, these galaxies give values of $H_0$ in the ratio $\lambda$.
\end{proposition}

\begin{proof}
Odd moments vanish, because the distributions depend on the velocity through $E$ and $L^2$ only.

\emph{Choice of $G_*$.} Make the neighbourhood so small that the quoted theorem applies in it, and choose $G_*$ in it so that the derivative of $\mathcal E$ has the largest rank $r$ that occurs there. The rank cannot drop under a small change, so it is $r$ at all forces near $G_*$. If the neighbourhood is small enough, the images move only a little, none is added or lost, and their radii $\theta_1,\dots,\theta_N$ stay distinct and in $(a_0,b_0)$. All images lie on the line through the source and the centre, and they are the only critical points of the Fermat potential on this line. It is therefore strictly monotone between neighbouring images, and at least one Fermat difference is not zero.

\emph{Independent quantities.} Put $u_j=x^2-\theta_j^2$. As long as all $\alpha(\theta_j)$ keep their values, the images stay in place, and $\phi(\bth_j)-\phi(\bth_1)$ changes exactly as $\psi(\theta_1)-\psi(\theta_j)$ does. A change $h$ of the force in the shell changes $\alpha(\theta_j)$, $\alpha'(\theta_j)$ and $\psi(\theta_1)-\psi(\theta_j)$ by the integrals of $h$ against, respectively,
\[
  C\theta_j\,u_j^{-1/2},\qquad C\bigl(\theta_j^2u_j^{-3/2}+u_j^{-1/2}\bigr),\qquad
  C\bigl(u_j^{1/2}-u_1^{1/2}\bigr),
\]
where each power counts only where its argument is positive and the power $-3/2$ is a finite part. These are $3N-1$ functionals, with $j\ge2$ in the last kind. Suppose that a linear combination of them has a kernel of class $C^1$ on $(a_0,b_0)$. Near $x=\theta_j$ all terms that belong to other radii are smooth, so a combination of $u_j^{-3/2}$, $u_j^{-1/2}$ and $u_j^{1/2}$ is of class $C^1$ there. The three powers are of different order at $u_j=0$, and none of them is of class $C^1$, so the three coefficients vanish, in this order. This holds for every $j$, and the combination is trivial. Since the kernels $e$ of the components of $\mathcal E$ are of class $C^1$, the $3N-1$ functionals are linearly independent of each other and of these components.

\emph{The family.} Let $\mathcal E_1,\dots,\mathcal E_r$ be components of $\mathcal E$ whose derivatives at $G_*$ are linearly independent. By the last step there is a space $S\subset C_c^\infty(a_0,b_0)$ of dimension $r+3N-1$ on which the derivatives at $G_*$ of $\mathcal E_1,\dots,\mathcal E_r$, of all $\alpha(\theta_j)$ and $\alpha'(\theta_j)$, and of $\psi(\theta_1)-\psi(\theta_j)$ for $j\ge2$ are linearly independent. By the inverse function theorem these quantities are coordinates on $G_*+S$ near $G_*$. So there is a smooth curve $G_\lambda$ in $G_*+S$ with $G_1=G_*$ along which the first three kinds are constant, while
\[
  \phi_\lambda(\bth_j)-\phi_\lambda(\bth_1)=\lambda\bigl(\phi_1(\bth_j)-\phi_1(\bth_1)\bigr),\qquad j=2,\dots,N .
\]
Hence all Fermat differences are multiplied by $\lambda$. On $G_*+S$ the derivative of $\mathcal E$ has the constant rank $r$ near $G_*$. By the constant rank theorem the remaining components of $\mathcal E$ are functions of $\mathcal E_1,\dots,\mathcal E_r$ there, so they are constant as well, and the quoted theorem gives the first part. Equal deflections at the images mean the same source position, nondegenerate images neither appear nor vanish for $\lambda$ near $1$, and the eigenvalues $1-\alpha/\theta$ and $1-\alpha'$ fix the fluxes.
\end{proof}

The order of the statements matters. For each $K$ there are such galaxies near a Plummer sphere whose stars carry a small enough share of the mass. This share can be the same for all $K$, but $G_*$ and the length of the interval may depend on $K$. We do not claim this freedom for every galaxy, nor for all moments at once. The same proof covers finitely many point sources at one redshift, if each of them satisfies the conditions of the proposition and all image radii are distinct.

The complete velocity distribution is not covered by this argument, and we make no claim about it.

\section{Intervals for a stated limit on the orbits}\label{sec:intervals}

Suppose now that the anisotropy is known only up to a limit, $|\beta(x)|\le b$ with a constant $b<1$, where $D=\beta P$. We ask for the largest and the smallest delay compatible with given light and a given dispersion map. The unknown is the mass profile $M(x)=x^2G(x)$, a nondecreasing nonnegative function. By Lemma~\ref{lem:orbit} it determines the orbits,
\begin{equation}\label{eq:DofM}
  x^3D(x)=\int_0^x y^3\nu\Giso\dd y-\int_0^x y\,\nu M\dd y,\qquad P=\Piso+D-\int_x^\infty\frac{D}{y}\dd y ,
\end{equation}
so $D$, $P$ and the delay $\Lambda(M)=\int_0^\infty k_{ij}M\,x^{-2}\dd x$ are affine in $M$. If $\Lambda$ is not zero for isotropic orbits, as in all our examples, the two images are ordered so that it is positive there. Put $e=b/(1+b)$. The admissible profiles are those for which $x^3D$ vanishes at both ends, $x^e\int_x^\infty P\dd y/y\to0$ at infinity, and
\begin{equation}\label{eq:adm}
  bP(x)-D(x)\ge0,\qquad bP(x)+D(x)\ge0\qquad\text{for all }x>0 .
\end{equation}
These conditions at the two ends exclude nothing. Let a solution of the Jeans equation have positive pressures, $|\beta|\le b$ and the given finite map. Since $P-p^2D/x^2\ge(1-b)P$ for $x\ge p$, its pressure is integrable at infinity. Then $\int_x^\infty P\dd y/y\le x^{-1}\int_x^\infty P\dd y$ is $o(x^{-1})$, and $e<1$. The second equation in \eqref{eq:DofM} follows as in the proof of Lemma~\ref{lem:orbit}, because the Abel transform $\mathcal A$ is injective on functions that are integrable at infinity. The first step of the proof below uses only this and gives $|D|\le bC$ with the function $C$ defined next, so $x^3D\to0$ at both ends by (D).

Let
\[
  C(x)=\frac{1}{1-b}\Bigl(\Piso(x)+e\,x^{-e}\int_x^\infty y^{e-1}\Piso\dd y\Bigr),\qquad
  m(x)=\frac{\int_0^{2x}y^3\nu\Giso\dd y+8b\,x^3C(2x)}{\int_x^{2x}y\,\nu\dd y}.
\]

\smallskip\noindent\textbf{Assumptions (D).} Both images lie off the centre. $\nu$ and $\Piso$ are positive and continuous, $\Piso$ is locally absolutely continuous with $\Piso'=-\nu\Giso$, $C$ is finite, $xC$ is integrable at infinity, $x^3C(x)\to0$ at $0$ and at infinity, and $x\nu$ is integrable at $0$. The isotropic profile $x^2\Giso$ is nonnegative and nondecreasing. At large radius $\nu$ decreases, $\nu(2x)/\nu(x)$ stays above a positive number, and $x\Giso$ and $C/\nu$ are bounded.

\begin{theorem}[Intervals]\label{thm:interval}
Let (D) hold and $0<b<1$.
\begin{enumerate}
\item The largest and the smallest value of $\Lambda$ over the admissible profiles are attained. Every value between them is attained too.
\item The largest value equals
\[
  \inf_{w}\ \sup_{M}\ \Bigl[\Lambda(M)+\sum_j w_j^{+}\bigl(bP-D\bigr)(x_j)+\sum_j w_j^{-}\bigl(bP+D\bigr)(x_j)\Bigr],
\]
where $w$ runs over nonnegative weights at finitely many radii $x_j$ and $M$ over the nonnegative nondecreasing functions with $M\le m$ for which $|D|\le bC$ and $x^3D$ vanishes at both ends. There is no duality gap. With $-\Lambda$ in place of $\Lambda$ the formula gives minus the smallest value.
\end{enumerate}
\end{theorem}

\begin{proof}
\emph{Bounds.} Let $M$ be admissible. Since $T=(1-\beta)P$, \eqref{eq:DofM} reads $T=\Piso-\int_x^\infty\eta\,T\dd y/y$ with $\eta=\beta/(1-\beta)\ge-e$. Hence $Y(x)=\int_x^\infty T\dd y/y$ satisfies $(x^eY)'\ge-x^{e-1}\Piso$. Since $x^eY\to0$ at infinity, $Y\le x^{-e}\int_x^\infty y^{e-1}\Piso\dd y$, and $T\le\Piso+eY\le(1-b)C$. So $P\le C$ and $|D|\le bC$. By \eqref{eq:DofM}, $\int_0^{2x}y\nu M\dd y\le\int_0^{2x}y^3\nu\Giso\dd y+8b\,x^3C(2x)$. Because $M$ is nondecreasing, the left side is at least $M(x)\int_x^{2x}y\nu\dd y$, and therefore $M\le m$. The difference of \eqref{eq:DofM} at $2x$ and at $x$ gives in the same way
\[
  M(x)\int_x^{2x}y\,\nu\dd y\le\int_x^{2x}y^3\nu\Giso\dd y+b\,x^3\bigl(8C(2x)+C(x)\bigr).
\]
By the last conditions in (D) the right side is $O(x^3\nu(x))$ and the integral on the left is at least a constant times $x^2\nu(x)$. So $M=O(x)$, that is, $G=O(1/x)$ at infinity, for every nondecreasing $M$ with $|D|\le bC$, with one constant for all of them. The deflection exists, and Theorem~\ref{thm:direct} applies to all these profiles; its proof needs only pressures that are locally absolutely continuous and a locally bounded force.

\emph{Compactness.} Let $\mathcal K$ be the convex set of all $M$ described in part 2. A sequence in $\mathcal K$ is bounded at every radius, so by Helly's theorem a subsequence converges at almost every $x$ to a nondecreasing $M\le m$. Along it $\int_0^xy\nu M\dd y$ converges, since $M(y)\le m(x)$ for $y\le x$ and $y\nu$ is integrable at $0$. Thus $D$ converges at every $x$, and $|D|\le bC$ persists. So do the limits of $x^3D$ at both ends, because $x^3C\to0$. As $C/y$ is integrable at infinity, $P$ converges as well, and $|P|\le\Piso+bC+b\int_x^\infty C\dd y/y=\Piso+bC+o(x^{-2})$ gives the required decay, since $e<1$. Finally $\Lambda$ converges by dominated convergence. The bound is $|k_{ij}|x^{-2}$ times the smaller of $m$ and a multiple of $x$; it is integrable because $k_{ij}$ vanishes inside the inner image and is $O(x^{-3})$ at infinity. For nondecreasing functions with the bound $M\le m$ this convergence is the same as convergence in $L^1$ on bounded intervals. Hence $\mathcal K$ is compact for it, $\Lambda$ is continuous on $\mathcal K$, and each condition in \eqref{eq:adm} at a fixed $x$ is closed. The admissible set is a closed convex subset of $\mathcal K$. This gives part 1.

\emph{Duality.} For a finite set $X$ of radii let $v_X$ be the maximum of $\Lambda$ over those $M\in\mathcal K$ that satisfy \eqref{eq:adm} on $X$. The sets decrease to the admissible set as $X$ grows (since $P$ and $D$ are continuous, a countable dense set of radii is enough), so by compactness the maximum $v$ over the admissible set is $\inf_Xv_X$. The isotropic profile lies in $\mathcal K$, by the first step with $D=0$, and satisfies \eqref{eq:adm} strictly, since there $D=0$ and $bP=b\Piso>0$. Only finitely many affine functions of $M$ are involved, and they map $\mathcal K$ onto a compact convex set in a finite-dimensional space. With a point that satisfies all constraints strictly, Lagrange duality holds there without a gap~\cite{rockafellar1970}, so $v_X$ is the minimum over weights on $X$ of the expression in part 2. Taking the infimum over $X$ proves the claim.
\end{proof}

For $b=0$ only the isotropic profile is left. Every choice of weights gives a rigorous bound, whether it is optimal or not. A computed set of weights is therefore a certificate that can be checked without trusting the program that found it. Further convex conditions, such as a density that falls outward, that is, does not increase, may be added to $\mathcal K$ without change if they are closed and the isotropic profile satisfies them.

The proof works in the same way for unequal limits $\beta_1\le\beta(x)\le\beta_2$ with $\beta_1<0<\beta_2<1$. The conditions \eqref{eq:adm} are then $\beta_2P-D\ge0$ and $D-\beta_1P\ge0$, one takes $e=-\beta_1/(1-\beta_1)<1$ and $1-\beta_2$ in place of $1-b$, and $\max(-\beta_1,\beta_2)$ replaces $b$ in the bounds on $D$ and $M$. The proof does not cover completely free orbits, for which $\beta_1=-\infty$ and $\beta_2=1$. For free orbits Dejonghe and Merritt~\cite[Section~5]{dejonghe1992} found the least mass and the least central density that a dispersion profile allows, by linear programming with positive pressures on a grid of radii and a density that falls outward. New here are the limit on the anisotropy, the delay as the quantity to be bounded, and bounds that can be certified.

The theorem is a statement about the Jeans equation. It does not say that the extreme profiles belong to a positive distribution function. For galaxies with positive distribution functions the intervals are therefore outer limits.

\begin{table}[t]
\centering
\caption{Intervals for $H_0$ divided by the value for isotropic orbits, for a stated limit $|\beta(x)|\le b$ at every radius. Hernquist light; the dispersion map is that of an isothermal sphere with isotropic orbits; opposite images at $1.3$ and $0.7$ Einstein angles. Ends are rounded outward. The intervals are those of the Jeans equation; positive distribution functions can only narrow them.}
\label{tab:intervals}
\begin{tabular}{llcccc}
\toprule
$R_{\mathrm{eff}}/\theta_E$ & density & $b=0.05$ & $b=0.1$ & $b=0.2$ & $b=0.3$\\
\midrule
0.5 & falls outward & 0.900--1.102 & 0.828--1.180 & 0.733--1.330 & 0.662--1.466\\
1   & falls outward & 0.891--1.113 & 0.815--1.198 & 0.715--1.356 & 0.639--1.494\\
2   & falls outward & 0.875--1.130 & 0.794--1.229 & 0.682--1.399 & 0.595--1.543\\
1   & only positive & 0.821--1.184 & 0.706--1.302 & 0.502--1.514 & 0.296--1.700\\
\bottomrule
\end{tabular}
\end{table}

Table~\ref{tab:intervals} gives numerical intervals. Each end comes with weights at no more than 200 radii. A separate program evaluates the resulting bound as a function of a single variable on more than 16000 radii: the radius of a uniform ball where the density must fall outward, and of a mass shell where it need only be positive. The radii run from $10^{-5}$ to $10^4$ Einstein angles; outside this range the function stays below its largest value inside. The program shares no code with the linear program that found the weights. This is a dense numerical check, not interval arithmetic. For each end we also give a mass profile that satisfies the limit at every radius and reaches the end to within $0.003$, or $0.005$ where the density need only be positive. Each of these profiles is a sum of uniform balls, or of shells, with $M\propto x$ in the limits $x\to0$ and $x\to\infty$, and one of the masses is defined by the exact virial condition. The limits of $\beta$ at both ends therefore follow from a formula. Between $10^{-9}$ and $10^{9}$ Einstein angles $\beta$ was computed on more than $60\,000$ radii, and outside this range explicit error terms bound it. As far as these checks can tell, the true intervals are not wider than shown, and at each end they are narrower by at most these amounts.

If $|\beta|\le0.1$ at every radius and the density falls outward, a perfect map of a galaxy with $R_{\mathrm{eff}}=\theta_E$ leaves a range from about $18$ per cent below to about $20$ per cent above the isotropic value; the values $0.817$ and $1.197$ are reached. These are worst cases over all profiles $\beta(x)$ within the limit, not error bars. The twins of Table~\ref{tab:twins}, which are built from full distribution functions, reach a smaller range. The images enter here only through the delay; adding the lens equation or extended arcs can only narrow the intervals.

\section{Flattened and rotating galaxies}\label{sec:flattened}

Real lens galaxies are not spheres. We measured the resulting error on mock galaxies with a known $H_0$. Light and mass are sums of Gaussians on oblate spheroids, $\nu\propto\sum_k s_k^{-1}(s_k+a)^{-3}e^{-m^2/2s_k^2}$ and $\rho\propto\sum_j s_j^{-2}e^{-m^2/2s_j^2}$ with $m^2=R^2+z^2/q^2$ and an axis ratio $q$ for each of them. The widths are evenly spaced in $\log s$, 27 from $0.008$ to $80\,\theta_E$ for the light and 28 from $0.008$ to $150\,\theta_E$ for the mass. Well inside this range of widths the light falls as $m^{-1}$ near the centre and as $m^{-4}$ far out, as in a Hernquist profile, and the mass density stays within $2$ per cent of the best-fitting $m^{-2}$ law between $0.03$ and $50\,\theta_E$. The length $a$ is set by $R_{\mathrm{eff}}$, the half-light radius along the long axis of the image. The mass is scaled so that the deflections at the distance $\theta_E$ on the two axes have the geometric mean $\theta_E$. The stellar motions follow from the axisymmetric Jeans equations with $\sigma_R=\sigma_z$, and all remaining motion is around the axis~\cite{emsellem1994,cappellari2008}. The observer averages the light, and the light times the mean square velocity, on circles of radius $0.02$ to $200\,\theta_E$ (a real one would use ellipses) and applies \eqref{eq:direct} with $D=0$ to the longest delay among the images between $0.1$ and $3\,\theta_E$ from the centre. These smooth lenses also have a faint image close to the centre, which is hard to observe; it is left out here and in all counts of images. The galaxies have $R_{\mathrm{eff}}/\theta_E=0.5$, $1$ and $2$. For each galaxy and viewing angle we drew forty sources uniformly from a disc of radius $0.18\,\theta_E$ about the axis, with the same random numbers in every case, and replaced those with a single image. Each case was run once without and once with an external shear of $0.07$ in a random direction; among the 5040 lenses are 1107 quads. For a round galaxy the formula returns the true value to within $0.01$ per cent for every lens, with the shape used or without. A second program, written from this description alone and with other methods of integration, gives the same $H_0$ for every single lens to within $0.0006$ of the true value.

\begin{table}[t]
\centering
\caption{Value of $H_0$ from the direct formula divided by the true value, for oblate mock galaxies with $R_{\mathrm{eff}}=\theta_E$ and no external shear. Mean over 40 lenses. ``Shape used'': the radial profile found from the stars is laid on ellipses with the axis ratio of the lens. The scatter between lenses is at most $0.101$ in the first line of each pair and $0.015$ in the second.}
\label{tab:flattened}
\begin{tabular}{llcccccc}
\toprule
axis ratio & & \multicolumn{6}{c}{inclination}\\
light, mass & formula & face-on & $30^\circ$ & $45^\circ$ & $60^\circ$ & $75^\circ$ & edge-on\\
\midrule
0.85, 0.95 & spherical  & 0.905 & 0.933 & 0.957 & 0.976 & 0.990 & 0.994\\
           & shape used & 0.905 & 0.934 & 0.962 & 0.990 & 1.010 & 1.018\\
0.75, 0.85 & spherical  & 0.870 & 0.899 & 0.910 & 0.909 & 0.902 & 0.899\\
           & shape used & 0.870 & 0.910 & 0.948 & 0.985 & 1.011 & 1.021\\
0.60, 0.75 & spherical  & 0.764 & 0.819 & 0.839 & 0.835 & 0.818 & 0.811\\
           & shape used & 0.764 & 0.842 & 0.915 & 0.984 & 1.032 & 1.049\\
\bottomrule
\end{tabular}
\end{table}

Two errors have to be distinguished. The first comes from the ellipticity of the lens. With the spherical formula, individual lenses scatter strongly, and in the worst case of the whole set (axis ratios $0.6$ and $0.75$, seen edge-on, $R_{\mathrm{eff}}=2\theta_E$) one of them is low by $50$ per cent. The images show this ellipticity. If the radial mass profile obtained from the stars is laid on ellipses of equal area with the axis ratio of the lens, the scatter at a given viewing angle falls to $1.5$ per cent or less in all cases computed, of which Table~\ref{tab:flattened} shows a part. The mock observer knew that axis ratio exactly.

The second error remains. The inclination of the galaxy is not observed, and it changes how the stellar motions project. Table~\ref{tab:orientation} gives the average over random orientations and the scatter from one orientation to another. With growing size of the galaxy the scatter falls, and the mean moves from slightly above the true value to clearly below it. The external shear changes the averages by at most $0.003$.

\begin{table}[t]
\centering
\caption{Value of $H_0$ with the shape used, divided by the true value, averaged over random orientations, and its scatter from one orientation to another. All values of the cosine of the inclination are equally likely; the average uses a cubic spline in $\cos^2i$ through the six views of Table~\ref{tab:flattened} and one at $15^\circ$. No external shear.}
\label{tab:orientation}
\begin{tabular}{lccc}
\toprule
axis ratio of light, mass & $R_{\mathrm{eff}}=0.5\,\theta_E$ & $R_{\mathrm{eff}}=\theta_E$ & $R_{\mathrm{eff}}=2\,\theta_E$\\
\midrule
0.85, 0.95 & $1.006\pm0.050$ & $0.981\pm0.033$ & $0.958\pm0.016$\\
0.75, 0.85 & $1.012\pm0.071$ & $0.972\pm0.044$ & $0.936\pm0.016$\\
0.60, 0.75 & $1.028\pm0.129$ & $0.959\pm0.084$ & $0.895\pm0.036$\\
\bottomrule
\end{tabular}
\end{table}

The mean square velocity must include ordered rotation. To see how much it matters, we left the excess of the mean square velocity around the axis over that in the other two directions out of the map and kept the galaxy, its images and its delays. Seen face-on, this changes nothing. Seen edge-on, the values for the second galaxy of Table~\ref{tab:flattened} fall from $1.021$ to $0.798$ with the shape used and from $0.899$ to $0.708$ with the spherical formula. An observer who subtracts the square of the mean velocity makes an error of this kind, whose size we did not compute.

The direct formula is thus exact for a sphere. For a single flattened galaxy with the shape used, the scatter and the mean shift of Table~\ref{tab:orientation}, added in quadrature, give an error of about $4$ to $13$ per cent. The mocks cover oblate galaxies with one mass profile and one form of the velocity ellipsoid, and assume maps that reach far beyond the images. Triaxial galaxies were not studied. Published analyses correct for axisymmetry as well~\cite{tdcosmo2026}.

\section{A sharp ceiling on magnification, and the mass inside a ring}\label{sec:ceiling}

We now drop the spherical symmetry. A thin lens has convergence $\kappa\ge0$, bounded and of compact support, and
\[
  m=\frac1\pi\int\kappa\dd^2\theta ,\qquad
  \bal(\bth)=\frac1\pi\int\kappa(\boldsymbol{x})\,\frac{\bth-\boldsymbol{x}}{|\bth-\boldsymbol{x}|^2}\dd^2x ,\qquad
  \boldsymbol{y}(\bth)=\bth-\bal(\bth).
\]
Thus $m=\theta_M^2$, where $\theta_M$ is the Einstein angle of a point lens of the same mass. The source is a uniform disc of radius $s>0$, and we put the origin at its centre. All its images together form the set $K=\{|\boldsymbol y|\le s\}$, and $\mu=\operatorname{area}(K)/(\pi s^2)$ is the total magnification, that is, the flux of all images divided by the flux without a lens. Unless we say otherwise, there is no external convergence or shear in this section. Several letters, among them $K$, $F$, $m$ and $q$, have a new meaning here.

\begin{theorem}[Magnification ceiling]\label{thm:ceiling}
For every $\kappa\ge0$ as above, whatever its shape and wherever its mass lies, $\operatorname{area}(K)\le\pi r_+^2$ with $r_+=\frac12\bigl(s+\sqrt{s^2+4m}\bigr)$. That is,
\begin{equation}\label{eq:ceiling}
  \mu\le\frac14\left(1+\sqrt{1+\frac{4m}{s^2}}\right)^{2},\qquad\text{equivalently}\qquad m\ge s^2\bigl(\mu-\sqrt\mu\bigr).
\end{equation}
For $\mu\ge1$ this is attained by the uniform sheet $\kappa=1-\mu^{-1/2}$ on a concentric disc of radius $s\sqrt\mu$.
\end{theorem}

There may be many images, with holes and with outlines of any form. The difficulty is a ray from the origin that leaves $K$ and enters it again further out: mass in the gap raises the deflection beyond it at little cost. We meet it with a random walk outside a simpler set that takes the place of $K$ (Step~1 of the proof). Whenever the walk would step into this set from the side or from above, it falls through it towards the origin, into the next gap; from below it cannot enter. The walk lives on a grid of \emph{cells} $(i,j)$, with an integer $i$, the \emph{height}, and with $j$ modulo $N$, the \emph{column}, where $N\ge3$. Later the height will be the logarithm of the distance from the origin and the column the direction. Some cells are \emph{blocked}: all cells of height $i\le i_0$, none of height $i>I$, and any set of cells between, where $I\ge i_0$. The others are \emph{free}. For a cell $z$ let $D(z)$ be the highest free cell at or below $z$ in its column. If there is none, we say that $D(z)$ is dead. Fix a height $X>I$. A walk on the free cells goes from $(i,j)$, with probability $\frac14$ each, to $D(i,j+1)$, to $D(i,j-1)$, to $D(i-1,j)$, and to $(i+1,j)$; if $(i+1,j)$ is blocked, it stays at $(i,j)$ instead of the last step. It stops when it is dead or has reached height $X$. For a cell $z$ of height at most $X$ let $p(z)$ be the probability that the walk from $D(z)$ reaches height $X$, with $p(z)=0$ if $D(z)$ is dead, and let
\[
  \sigma(i,j)=p(i+1,j)+p(i-1,j)+p(i,j+1)+p(i,j-1)-4\,p(i,j),\qquad i<X .
\]

\begin{lemma}\label{lem:walk}
(a) $p(i-1,j)\le p(i,j)$, with equality if $(i,j)$ is blocked. (b) $\sigma=0$ on the free cells, and $\sigma\ge0$ on the blocked ones.
\end{lemma}

\begin{proof}
(a) From every free cell at most $X-i_0$ steps down in a row lead to death, so the walk stops almost surely. Let two walks start in one column and make the same choices. The steps to the side and down keep their order, because $D(i,j)$ does not descend when $i$ grows. So does the step up: if the walks are at heights $i<i'$, the lower one comes at most to $i+1\le i'$. Hence they stay in one column and in the same order until the upper one stops. If the lower one reaches height $X$, the upper one has reached it too; if the upper one dies, so does the lower one. This proves the inequality. If $(i,j)$ is blocked, $D(i,j)=D(i-1,j)$.

(b) At a free cell $\sigma=0$ is the equation of the walk, since $p(i+1,j)=p(i,j)$ if $(i+1,j)$ is blocked. Let $(i,j)$ be blocked. If $D(i,j)$ is dead, $p(i,j)=0$ and $\sigma(i,j)\ge0$. Otherwise $D(i,j)=(k,j)$ with $k<i$. The cells of the column from height $k+1$ to $i$ are blocked, so $p$ has the same value on them and on $(k,j)$. The equation $\sigma(k,j)=0$ then reads
\[
  p(k,j+1)+p(k,j-1)-2\,p(k,j)=p(k,j)-p(k-1,j)\ge0 .
\]
By (a), $p(i,j\pm1)\ge p(k,j\pm1)$, so $p(i,j+1)+p(i,j-1)-2p(i,j)\ge0$ as well. The rest of $\sigma(i,j)$ is $p(i+1,j)+p(i-1,j)-2p(i,j)=p(i+1,j)-p(i,j)\ge0$.
\end{proof}

\begin{lemma}\label{lem:levels}
Let $W(c)=\sum_j\bigl[p(c,j)-p(c-1,j)\bigr]$, and let $n(c)$ be the number of blocked cells of height $c$. If $i_0<c\le I$ and $X\ge2I-i_0$, then
\[
  W(c)\le\frac{N-n(c)}{X-c} .
\]
\end{lemma}

\begin{proof}
Put $\ell=X-c\ge1$. For a function $u$ of the column, take the function on the heights $0,\dots,\ell$ that equals $u$ at height $0$, vanishes at height $\ell$, and satisfies the discrete Laplace equation between them (the equation $\sigma=0$ with this function in place of $p$). Let $Su(j)$ be its value at height $1$. Its sum over a height is linear in the height, so $\sum_jSu(j)=(1-\frac1\ell)\sum_ju(j)$. By the maximum principle $Su\ge0$ if $u\ge0$. Hence the operator
\[
  Tu(j)=u(j)-Su(j)-\bigl[u(j+1)+u(j-1)-2u(j)\bigr]
\]
has no positive entry off the diagonal, and $\sum_jTu(j)=\frac1\ell\sum_ju(j)$. Let $f=p(c,\cdot)$, $g=p(c-1,\cdot)$ and $w=f-g$. By Lemma~\ref{lem:walk}, $w\ge0$, and $w=0$ on the set $A$ of the $n(c)$ columns in which height $c$ is blocked.

\emph{Below.} We have $\sigma\ge0$ at all heights below $c-1$, and $p=0$ at height $c-1-\ell\le2I-1-X<i_0$. By the maximum principle $p(c-2,\cdot)\le Sg$. So $\sigma(c-1,\cdot)\ge0$ gives $w\ge Tg$. For $j$ in $A$ it follows that
\[
  Tf(j)=Tg(j)+Tw(j)\le w(j)+Tw(j)=Tw(j)\le0 ,
\]
because $w(j)=0$ and $w\ge0$.

\emph{Above.} Between the heights $c$ and $X$ we have $\sigma\ge0$, and $p$ equals $f$ at height $c$ and $1$ at height $X$. So $p(c+1,\cdot)\le Sf+\frac1\ell$. For $j$ not in $A$ the equation $\sigma(c,j)=0$ gives
\[
  w(j)=p(c+1,j)-f(j)+\bigl[f(j+1)+f(j-1)-2f(j)\bigr]\le\tfrac1\ell-Tf(j).
\]
Sum over these $j$. Since $Tf\le0$ on $A$,
\[
  W(c)=\sum_{j\notin A}w(j)\le\frac{N-n(c)}\ell-\sum_{j\notin A}Tf(j)\le\frac{N-n(c)}\ell-\sum_jTf(j)\le\frac{N-n(c)}\ell .\qedhere
\]
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:ceiling}]
\emph{Step 1: a simpler claim.} Let $q(\bth)=\bth\cdot\bal(\bth)$. We shall prove, for every $\kappa$ as above,
\begin{equation}\label{eq:area}
  \operatorname{area}\{\bth:\ q(\bth)\ge|\bth|^2\}\le\pi m .
\end{equation}
This implies the theorem. On $K$ we have $|\bth|^2-q=\bth\cdot\boldsymbol y\le s|\bth|\le\frac{s}{2r_+}|\bth|^2+\frac12sr_+$, so $q+\frac12sr_+\ge\bigl(1-\frac{s}{2r_+}\bigr)|\bth|^2$, where $r_+\ge s$. Add a uniform disc of mass $\frac12sr_+$ and radius $\varepsilon$ about the origin. Outside this disc it adds $\frac12sr_+$ to $q$. So the part of $K$ outside it lies in the set of \eqref{eq:area} for the new convergence divided by $1-\frac{s}{2r_+}$. Since $r_+^2-sr_+=m$, the mass is now $(m+\frac12sr_+)/(1-\frac{s}{2r_+})=r_+^2$. For $\varepsilon\to0$ this gives $\operatorname{area}(K)\le\pi r_+^2$. The equality case is a direct computation.

\emph{Step 2: smooth lenses are enough.} Let $\kappa_\varepsilon$ be a mollified $\kappa$ of the same mass, with the deflection $\bal_\varepsilon$. As $\bal$ is continuous and tends to zero at infinity, $\delta_\varepsilon=\sup|\bal_\varepsilon-\bal|\to0$. Where $q\ge|\bth|^2$ and $|\bth|\ge t>0$, we have $\bth\cdot\bal_\varepsilon\ge(1-\delta_\varepsilon/t)|\bth|^2$. So \eqref{eq:area} for the smooth convergence $\kappa_\varepsilon/(1-\delta_\varepsilon/t)$ bounds the area of this set by $\pi m/(1-\delta_\varepsilon/t)$. Let first $\varepsilon\to0$ and then $t\to0$.

\emph{Step 3: the grid.} Let $\kappa$ be smooth. Put $\bth=e^\tau(\cos\varphi,\sin\varphi)$, and let $\psi$ be the lens potential $\frac1\pi\int\kappa(\boldsymbol x)\log|\bth-\boldsymbol x|\dd^2x$. Then
\[
  q=\frac{\partial\psi}{\partial\tau},\qquad \frac{\partial^2\psi}{\partial\tau^2}+\frac{\partial^2\psi}{\partial\varphi^2}=2e^{2\tau}\kappa\ge0 ,
\]
and by the multipole expansion $\psi-m\tau$ and all its derivatives are $O(e^{-\tau})$ for $\tau\to\infty$. Fix $\tau_0<0$, the step $d=2\pi/N\le1$ and a shift $(a,b)\in[0,d)^2$. The cell $(i,j)$ stands for the point with $\tau_i=id+a$ and $\varphi_j=jd+b$, and $\psi(i,j)$ is the value of $\psi$ there. Let $i_0$ be the largest integer with $i_0d\le\tau_0$. The cells of height $i\le i_0$ are blocked, and those above are blocked if $q\ge e^{2\tau}$ at their point. The set in \eqref{eq:area} is bounded, so we can choose $I$ independent of the shift and with $Id$ bounded. We let $X\to\infty$ while $d$ and the shift are fixed. By $C$ we denote constants that depend on $\kappa$ and $\tau_0$ only.

\emph{Step 4: $\sigma$ from below.} As $p=0$ up to height $i_0$, the sum of $\sigma$ over all cells below height $c$ is $W(c)$, for $i_0<c\le X$. So $W$ does not decrease, and it has a constant value $\Phi$ for $I<c\le X$, where all cells are free. The sum of $p$ over a height grows from $0$ at $i_0$ to $N$ at $X$ with the increments $W(c)$, so $\Phi>0$. Let $\varrho=\sigma/\Phi$, a set of weights on the blocked cells with sum $1$. Above height $I$ the sum of $p$ over a height grows by $\Phi$ with every step, so $\Phi\,(X-I)=N-\sum_jp(I,j)$. If the walk had no upper end, it would always come back from above to height $I$ or below, and from there it goes straight down to death with a probability of at least $4^{-(I-i_0)}$. So it would die almost surely. Hence $p(I,j)\to0$, and $\Phi\,(X-c)\to N$ for every fixed $c$. Let $\varrho_c$ be the sum of the weights at the heights $\ge c$. Lemma~\ref{lem:levels} gives
\begin{equation}\label{eq:rholow}
  \varrho_c=1-\frac{W(c)}\Phi\ge1-\frac{N-n(c)}{\Phi\,(X-c)}\longrightarrow\frac{n(c)}N ,\qquad i_0<c\le I .
\end{equation}

\emph{Step 5: $\sigma$ from above.} Let $U(i,j)=\psi(i+1,j)-\psi(i,j)$, and let $\chi(i,j)$ be the sum of $\psi$ over the four neighbours of $(i,j)$ minus $4\psi(i,j)$. Summation by parts, first over both indices and then over $i$, gives with $p=0$ at the heights $i\le i_0$ and $p=1$ at height $X$
\[
  \sum_{i<X}\sum_j\sigma U=\sum_j\bigl[U(X-1,j)-p(X-1,j)\bigl(U(X,j)-\chi(X,j)\bigr)\bigr]-\sum_{i_0<i<X}\sum_j\chi(i,j)\bigl[p(i,j)-p(i-1,j)\bigr].
\]
By Taylor's formula and the sign of $\kappa$, $\chi(i,j)\ge-Cd^4e^{-\tau_i}$. The brackets in the last sum are not negative, and their sum over $j$ is $W(i)\le\Phi$. So the last term, with its sign, is at most $C\Phi d^4\sum_ie^{-\tau_i}\le C\Phi d^3$. In the first sum $U=md+O(e^{-dX})$ and $\chi=O(e^{-dX})$, so it is $md\sum_j\bigl(1-p(X-1,j)\bigr)=md\,\Phi$ up to $O(Ne^{-dX})$, which is small against $\Phi$ because $\Phi X\to N$. Hence $\frac1d\sum\varrho U\le m+Cd^2+o(1)$ for $X\to\infty$. Now $U/d$ is the mean of $q$ over a step of length $d$, so $U/d\ge q-Cd$ at the heights from $i_0$ to $I$. There are no weights below $i_0$. At $i_0$ we have $q\ge-|\bth|\max|\bal|\ge-C_1e^{\tau_0}-Cd$ with $C_1=\max|\bal|$, and on the blocked cells above it $q\ge e^{2\tau_i}$. Together,
\begin{equation}\label{eq:rhohigh}
  \sum_{i>i_0}\sum_j\varrho(i,j)\,e^{2\tau_i}\le m+Cd+C_1e^{\tau_0}+o(1)\qquad(X\to\infty).
\end{equation}

\emph{Step 6: the area.} Since $e^{2\tau_i}\ge\sum_{i_0<c\le i}(e^{2\tau_c}-e^{2\tau_{c-1}})$, the left side of \eqref{eq:rhohigh} is at least $\sum_{i_0<c\le I}(e^{2\tau_c}-e^{2\tau_{c-1}})\varrho_c$. Let $X\to\infty$ and use \eqref{eq:rholow}:
\[
  \frac1N\sum_{i_0<c\le I}\bigl(e^{2\tau_c}-e^{2\tau_{c-1}}\bigr)\,n(c)\le m+Cd+C_1e^{\tau_0}.
\]
The walk has disappeared from this inequality, and the left side is a sum over the grid points in the set of \eqref{eq:area} above height $i_0$. Take the mean over all shifts $(a,b)$. As $Nd=2\pi$, the left side becomes the integral of $(e^{2\tau}-e^{2\tau-2d})/(2\pi d)$ over the part of this set with $\tau\ge(i_0+1)d$. Let $d\to0$. Then $(i_0+1)d\to\tau_0$, the integrand tends to $e^{2\tau}/\pi$ uniformly on the bounded set, and $e^{2\tau}\dd\tau\dd\varphi$ is the element of area. So the part of the set with $|\bth|>e^{\tau_0}$ has at most the area $\pi m+\pi C_1e^{\tau_0}$. For $\tau_0\to-\infty$ this is \eqref{eq:area}.
\end{proof}

The uniform sheet is not the only lens that reaches the ceiling. A circular lens does so whenever its mass lies within $r_+$ and the mass inside each radius $\rho\le r_+$ is between $\rho^2-s\rho$ and $\rho^2+s\rho$. The theorem agrees with numerical experience: two separate searches with mass inside and outside the image, one with 600 and one with 48 optimized configurations, found no value above \eqref{eq:ceiling} itself by more than a relative $2\times10^{-4}$, about the size of their grid errors.

So among all lenses of given mass without an outer field, none magnifies a uniform disc more than a uniform sheet of the right size, a plain magnifying glass. This holds even if all images are added. A point mass stays below. On the axis it reaches only $\sqrt{1+4m/s^2}$~\cite{wittmao1994}. For a source much larger than the Einstein angle the two agree to first order, $\mu\simeq1+2m/s^2$, the known limit for large sources~\cite{agol2003}. For a small source they differ strongly: the ceiling grows as $m/s^2$ and the point lens only as $2\sqrt m/s$.

Two earlier results on arbitrary lenses are of another kind. Schneider~\cite{schneider1984} proved the opposite side: behind any transparent lens at least one image is at least as bright as the source would be without it. Kovner~\cite{kovner1989} found the largest excess of source counts over all distributions of the magnification with a given mean; the mass of the lens does not enter there.

Read from right to left, \eqref{eq:ceiling} is a lower bound on mass. A lens without an outer field that doubles the flux of a uniform disc of radius $s$, all images counted, has at least the mass $m=(2-\sqrt2)\,s^2$, whatever its density profile and wherever the mass lies.

The outline of a single image tells more. Let $F$ be one image with its holes filled, that is, a connected component of $K$ together with the bounded components of its complement. We assume that $F$ has positive area. Let $\Omega$ be the complement of $F$, let $\omega$ be the equilibrium measure of $F$, which lives on the boundary of $F$, let $\boldsymbol c=\int\bth\dd\omega$ be its centre, and let $G_\Omega$ be the Green function of $\Omega$ with pole at infinity. These depend on the outline of the image only.

\begin{lemma}\label{lem:harm}
For every fixed $\boldsymbol a$,
\begin{equation}\label{eq:harm}
  \int(\bth-\boldsymbol a)\cdot\bal\dd\omega=\frac1\pi\int\kappa\,w_{\boldsymbol a}\dd^2x,\qquad
  \int\bal\dd\omega=-\frac1\pi\int_\Omega\kappa\,\nabla G_\Omega\dd^2x ,
\end{equation}
where $w_{\boldsymbol a}=1$ on $F$ and $w_{\boldsymbol a}(\boldsymbol x)=1-(\boldsymbol x-\boldsymbol a)\cdot\nabla G_\Omega(\boldsymbol x)$ on $\Omega$.
\end{lemma}

\begin{proof}
Let $v(\boldsymbol x)=\int\log|\boldsymbol z-\boldsymbol x|\dd\omega(\boldsymbol z)$. By Frostman's theorem~\cite{ransford1995}, $v=\log\operatorname{cap}(F)$ on $F$ outside a set of zero area, and $v=\log\operatorname{cap}(F)+G_\Omega$ on $\Omega$. The function $v$ has locally integrable weak derivatives, and $\nabla v(\boldsymbol x)=-\int\frac{\boldsymbol z-\boldsymbol x}{|\boldsymbol z-\boldsymbol x|^2}\dd\omega(\boldsymbol z)$ for almost every $\boldsymbol x$. The gradient of such a function vanishes almost everywhere on a set where the function is constant~\cite{gilbarg2001}, so $\nabla v=0$ almost everywhere on $F$. Since $(\boldsymbol z-\boldsymbol a)\cdot(\boldsymbol z-\boldsymbol x)=|\boldsymbol z-\boldsymbol x|^2+(\boldsymbol x-\boldsymbol a)\cdot(\boldsymbol z-\boldsymbol x)$,
\[
  \int\frac{(\boldsymbol z-\boldsymbol a)\cdot(\boldsymbol z-\boldsymbol x)}{|\boldsymbol z-\boldsymbol x|^2}\dd\omega(\boldsymbol z)=1-(\boldsymbol x-\boldsymbol a)\cdot\nabla v(\boldsymbol x)=w_{\boldsymbol a}(\boldsymbol x)
\]
for almost every $\boldsymbol x$. Integrate this and the formula for $\nabla v$ against $\kappa(\boldsymbol x)/\pi$. The order of integration may be exchanged because $\kappa$ is bounded.
\end{proof}

\begin{theorem}[Mass of a ring of any shape]\label{thm:ring}
Let a source of radius $s$, at an unknown position $\boldsymbol b$, have an image whose outer boundary encloses the region $F$. Let $V=\int|\bth-\boldsymbol c|^2\dd\omega$ be the spread of the outline about its centre $\boldsymbol c$, and
\[
  m_F=\frac1\pi\int_F\kappa\dd^2x+\frac1\pi\int_\Omega\kappa\,w_{\boldsymbol c}\dd^2x .
\]
Then
\begin{equation}\label{eq:ring}
  \bigl|\,V-m_F\,\bigr|\le s\sqrt V .
\end{equation}
If no mass projects outside $F$, then $m_F=m$ and $|\boldsymbol c-\boldsymbol b|\le s$. The bound \eqref{eq:ring} is sharp: a uniform sheet that images the source as a concentric disc attains it.
\end{theorem}

\begin{proof}
On the support of $\omega$ we have $|\boldsymbol y-\boldsymbol b|=s$. By Lemma~\ref{lem:harm} and $\int(\bth-\boldsymbol c)\dd\omega=0$,
\[
  m_F=\int(\bth-\boldsymbol c)\cdot\bal\dd\omega=\int(\bth-\boldsymbol c)\cdot(\bth-\boldsymbol y)\dd\omega=V-\int(\bth-\boldsymbol c)\cdot(\boldsymbol y-\boldsymbol b)\dd\omega .
\]
The last integral is at most $s\sqrt V$ in absolute value. Without mass in $\Omega$ the second identity in \eqref{eq:harm} gives $\int\boldsymbol y\dd\omega=\boldsymbol c$, hence $|\boldsymbol c-\boldsymbol b|\le s$.
\end{proof}

Both $\boldsymbol c$ and $V$ follow from the outline of the ring alone. No symmetry and no density profile is assumed. For a circular ring $V$ is the square of its outer radius.

The halo of a real galaxy extends far beyond the ring. The theorem says what this mass does: it counts with the weight $w_{\boldsymbol c}$, which again depends on the outline only. The weight vanishes for a circular outline. For any outline a circular shell that encloses the ring contributes nothing, since it exerts no force inside. At large distance $w_{\boldsymbol c}$ falls as the inverse square of the distance, because $\omega$ has no dipole about $\boldsymbol c$. Only the tide of the outer mass is left. An external convergence and shear $E$ as in \eqref{eq:lens} is included by subtracting $\int(\bth-\boldsymbol c)\cdot E(\bth-\boldsymbol c)\dd\omega$ from $V$ in \eqref{eq:ring}, but not in $\sqrt V$.

\subsection*{An image that is already sheared}

A clump of dark matter in a lens galaxy acts on an image that the galaxy has already distorted. Near a minimum of the arrival time we model the galaxy by a constant matrix with eigenvalues $l_1,l_2>0$, so that $\boldsymbol y=A\bth-\bal$ with $A=\operatorname{diag}(l_1,l_2)$ and $\bal$ is the deflection of the clump of mass $m$. The clump multiplies the flux by $q=l_1l_2\operatorname{area}(K)/(\pi s^2)$, where $K=\{|\boldsymbol y|\le s\}$ is again the set of all images. Let $F$ now be the whole of $K$ with its holes filled.

\begin{theorem}[Least mass behind a brightening]\label{thm:shear}
(i) A clump of mass
\begin{equation}\label{eq:patch}
  m=\frac{l_1+l_2}{2\,l_1l_2}\,s^2\bigl(q-\sqrt q\bigr)
\end{equation}
can multiply the flux by at least $q\ge1$. A uniform elliptical sheet with semi-axes $s\sqrt q/l_1$ and $s\sqrt q/l_2$ does it.

(ii) Let $\bar l=\frac12(l_1+l_2)$ and $\gamma=\frac12|l_1-l_2|$. If $F$ is connected and contains all of the clump, then
\begin{equation}\label{eq:shearbound}
  q\le\frac{l_1l_2}{s^2}\,\max\bigl\{c^2-b^2:\ c\ge b\ge0,\ c>0,\ |\gamma c-\bar lb|\le s,\ \bar lc-\gamma b-\tfrac mc\le\sqrt{s^2-(\gamma c-\bar lb)^2}\,\bigr\}.
\end{equation}
\end{theorem}

\begin{proof}
(i) Inside a uniform ellipse with semi-axes $a_1,a_2$ and mass $m$ the deflection is~\cite{bourassa1975}
\[
  \alpha_i=\frac{2m\,\theta_i}{a_i(a_1+a_2)},\qquad i=1,2 .
\]
With $a_i=s\sqrt q/l_i$ and \eqref{eq:patch}, $\frac{2m}{a_1+a_2}=s\sqrt q-s$. Hence $y_i=s\,\theta_i/a_i$, and the ellipse is mapped onto the source.

(ii) We use complex notation in the plane. Let $g(w)=cw+b_0+b_1/w+\dots$ map $|w|>1$ conformally onto the complement of $F$, with $c=\operatorname{cap}(F)>0$~\cite{pommerenke1992}. All mass lies in $F$, so $\overline{\alpha(g(w))}$ is analytic in $|w|>1$ and equals $\frac{m}{c\,w}+O(w^{-2})$. With $\gamma'=\frac12(l_1-l_2)$, the function $y(g(w))=\bar l\,g+\gamma'\bar g-\alpha(g)$ on $|w|=r$ has, in the limit $r\downarrow1$, the Fourier coefficients
\[
  P=\bar lc+\gamma'\bar b_1-\frac mc\quad\text{of }w,\qquad Q=\bar lb_1+\gamma'c\quad\text{of }w^{-1}.
\]
Since $|y|\to s$ at the boundary of $F$, Parseval's identity gives $|P|^2+|Q|^2\le s^2$. Put $b=|b_1|$. Then $|P|\ge\bar lc-\gamma b-\frac mc$ and $|Q|\ge|\gamma c-\bar lb|$, so $c$ and $b$ satisfy the conditions in \eqref{eq:shearbound}. By the area theorem, $\operatorname{area}(F)=\pi\bigl(c^2-\sum_kk|b_k|^2\bigr)\le\pi(c^2-b^2)$, and $\operatorname{area}(K)\le\operatorname{area}(F)$. Since $l_1l_2>0$, the conditions in \eqref{eq:shearbound} bound $c$, and $c^2-b^2\to0$ for $c\to0$, so the maximum exists.
\end{proof}

For $l_1=l_2=1$ the two parts coincide and give \eqref{eq:ceiling} again. With shear they do not. In twelve cases, with eigenvalues $(1,1)$, $(0.8,0.4)$, $(0.7,0.2)$ and $(0.9,0.1)$ and $m/s^2=0.1$, $0.5$ and $2$, the two bounds on $q$ differ by less than $1.2$ per cent. For eigenvalues $(0.4,0.8)$ and $m/s^2=0.3$, $1$ and $3$, a numerical search found clumps that do better than the sheet by $0.03$, $0.16$ and $0.29$ per cent. The smallest of these gains is more than ten times its counting error. So the sheet is not the best clump in these three cases; we have no proof for others, and at $m/s^2=0.1$ the search found nothing better than the sheet. Part (ii) allows at most $0.07$, $0.26$ and $0.50$ per cent. The comparison is approximate, because the clumps of the search are sums of Gaussians, which have no edge, while part (ii) asks that the filled image contain all of the clump. We have no bound at saddle points of the arrival time.

\section{An observed lens}\label{sec:data}
We applied the method of Section~\ref{sec:intervals} to the quadruply imaged quasar RXJ1131$-$1231, for which spatially resolved stellar motions are public. The data are six bins of $v_{\mathrm{rms}}$ from JWST~\cite{shajib2026} and eight from the Keck telescope~\cite{shajib2023}, each with its covariance matrix and blurring as released with~\cite{tdcosmo2025}, the positions of images A and D and of the lens~\cite{keeley2025}, and the delay of $92.5$ days between the two images~\cite{millon2020}. The Einstein angle is $1.63$ arcseconds and the redshifts are $0.295$ and $0.654$~\cite{tdcosmo2025}. Radii are measured from the centre of the lens light, since the stars are the tracer. If the centre of mass of the lens model in~\cite{keeley2025} is used instead, $0.03$ arcseconds away, all ends in Table~\ref{tab:rxj} are $3$ to $5.5$ per cent lower, and the range from $34$ to $83$ becomes $32$ to $80$. The light profiles are the two double S\'ersic profiles of the release~\cite{tdcosmo2025}, one in the F814W band for the Keck data and one with an infrared part for the JWST data. The lens is treated as spherical, and its small satellite galaxy is ignored. The mass profile is free, except that its density falls outward and that the mean convergence of the galaxy inside the Einstein angle is at most $1$, the rest being an external convergence. This assumes that the external convergence is not negative. If it may be as low as $-0.05$, the lower ends in Table~\ref{tab:rxj} fall by less than $0.5$, those for both instruments by less than $0.2$, and the upper ends move by less than $0.02$. Each light profile is treated as a tracer of its own, with its own orbits. The orbits are isotropic, or the anisotropy may vary with radius between $-0.25$ and $0.24$. These limits correspond to $0.87\le\sigma_t/\sigma_r\le1.12$, the range that the published analysis allows for an anisotropy that is constant with radius~\cite{tdcosmo2025}. The universe is flat with a cosmological constant and $\Omega_{\mathrm m}=0.3$. The error of the delay, two per cent, is not included; it is small against the ranges found.

\begin{table}[t]
\centering
\caption{Values of $H_0$ (km\,s$^{-1}$\,Mpc$^{-1}$) allowed by the public stellar motions of RXJ1131$-$1231, its Einstein angle and the delay between images A and D, for any density that falls outward. Up to the rounding stated at the end, the ranges contain all profiles whose $\chi^2$ exceeds the smallest one by no more than the stated amount; we attach no probability to these limits. They are ranges of solutions of the Jeans equation; positive distribution functions can only narrow them. The residuals are $(v^2_{\mathrm{model}}-v^2)/(2v)$ with the measured $v=v_{\mathrm{rms}}$, which keeps the problem linear in the mass. The ends are the outer bounds from weak duality, rounded to the nearest integer, so that a printed end may lie up to $0.5$ inside the bound.}
\label{tab:rxj}
\begin{tabular}{llccc}
\toprule
data & orbits & smallest $\chi^2$ & $\Delta\chi^2\le1$ & $\Delta\chi^2\le4$\\
\midrule
JWST, 6 bins & isotropic & 1.3 & 41--113 & 32--125\\
JWST, 6 bins & $-0.25\le\beta\le0.24$ & 0.0 & 31--123 & 26--139\\
JWST and Keck, 14 bins & isotropic & 9.9 & 37--68 & 32--88\\
JWST and Keck, 14 bins & $-0.25\le\beta\le0.24$ & 1.3 & 34--83 & 27--104\\
\bottomrule
\end{tabular}
\end{table}

Table~\ref{tab:rxj} shows the result. The ranges are those of the Jeans equation. We did not ask for positive distribution functions, which can only narrow them. The calculation uses two image positions, one delay, the Einstein angle, the light profile and the stellar motions. The other two images, the fluxes and the arcs are not fitted. The data leave a wide range even for isotropic orbits. The reason is the one given after Theorem~\ref{thm:direct}: the formula uses the stars outside the inner image, here outside $1.15$ arcseconds, and the maps end at $1.3$ and $1.5$ arcseconds, while image A lies at $2.09$. Further out the mass is constrained only indirectly: by the projected motions, since every bin also contains stars far in front of and behind the centre of the lens, by the Einstein angle, and by the condition that the density falls. Without the Einstein angle the lower ends fall by $0.8$ to $5.1$ and the upper ends hardly change. With residuals in $v_{\mathrm{rms}}$ itself the ends for $\Delta\chi^2\le1$ move by at most $0.8$ and those for $\Delta\chi^2\le4$ by at most $1.6$. For this comparison the ends of that problem were closed from both sides within $0.11$ as well. The choice of the light profile matters more: with the F814W profile for both instruments the ends move by up to $13.5$. A recent calculation finds that no broad-band profile is exactly the right weight for the stellar motions~\cite{fores2026}.

Each end of a range is closed from both sides. For each end we computed a solution of the Jeans equation, a mass profile with its orbits, that comes within $0.11$ km\,s$^{-1}$\,Mpc$^{-1}$ of it and keeps all limits with a margin: its $\chi^2$ stays at least $0.003$ below the allowed value, counted from a lower bound of the smallest $\chi^2$ that comes from the same duality, and its mean convergence stays below $0.9999$. The changes quoted above for another centre, a negative external convergence, no Einstein angle and another light profile are changes of the outer bounds; the change of a true end may differ from them by up to $0.11$. That no solution goes further follows from weak duality. Let bin $j$ measure $\int(a_jT+b_jP)\dd x$, choose a weight $w_j$ for each bin, and let $y$ solve
\[
  x^2y'=\min_\beta\Bigl[\sum_jw_j\bigl(b_j+(1-\beta)a_j\bigr)-2(1-\beta)\,x\,y\Bigr],\qquad y(0)=0,
\]
where $\beta$ takes the two limits. Multiply the Jeans equation, in the form $(x^2P)'=2xT-\nu M$, by $y$ and integrate. The boundary terms vanish, since $y$ is of order $x$ at the centre and, for $\beta<\frac12$, of order $1/x$ at large radius, and we require $x^3P\to0$ at the centre and $xP\to0$ far out. For all allowed orbits the weighted sum of the bins is then at least $\int y\,\nu M\dd x$; with two tracers the two integrals add up. A density that falls outward is a positive mixture of uniform balls. If $\int y\,\nu M\dd x$ is at least the delay for every such ball, it is so for every allowed mass, and the delay is at most $\sum_jw_jd_j+\chi\,|w|$, where $d_j=v_j^2$ with the measured $v_{\mathrm{rms}}=v_j$ in bin $j$, $\chi^2$ is the allowed value, and $|w|$ is the norm that belongs to the covariance matrix of the $d_j$, whose elements are $4v_jv_k$ times those of the $v_j$. The lower end follows in the same way with the opposite sign, and the Einstein angle enters through the mean convergence inside it, which is at most one, with a further weight that must not be negative. The weights come from a numerical search and may miss the inequality for some balls by a little. A small multiple of equal weights on all bins, for which it holds with a margin, is then mixed in. Since $\int y\,\nu M\dd x$ is concave in the weights, the inequality then holds for these balls as well. With such weights, checked on a dense set of ball radii from a point mass upwards, the two sides differ by at most $0.11$ km\,s$^{-1}$\,Mpc$^{-1}$, the cost of this step included. This is a numerical check, not interval arithmetic; on grids four to eight times finer the outer bounds move by less than $0.01$. With residuals in $v_{\mathrm{rms}}$ the weights are found anew, and only the last step changes. Let $V_j$ be the mean square velocity of a model in bin $j$. As a function of the $\sqrt{V_j}$, the sum $\sum_jw_jV_j$ is quadratic, and the allowed $\chi^2$ confines them to an ellipsoid. Every Lagrange multiplier for which the resulting quadratic form is negative definite gives an upper bound on its largest value there, and we use the smallest of these bounds.

This is not a measurement of $H_0$, and it is not a criticism of the published ones. Those use explicit mass models and the shape of the extended arcs, which fixes the slope of the mass profile between the images once a family of such models is assumed~\cite{shajib2023,tdcosmo2026}. That the delay depends mainly on the mean surface density in the annulus between the images was shown by Kochanek~\cite{kochanek2002}. The width of the ranges suggests that much of the final precision comes from these two ingredients. If the orbits are known, the formula shows what could replace them: stellar motions measured between one and a few Einstein angles.

\section{Conclusions}\label{sec:conclusions}
Images and a map of the velocity dispersion do not determine the Hubble constant, even if both are perfect. Two spherical galaxies that share them can differ in $H_0$ by as much as the early-Universe and local values do. They differ in the dark halo and in the stellar orbits, and the direct formula shows exactly how the orbits enter.

Four consequences follow for observations. The formula needs stellar motions outside the inner image, about where the maps of RXJ1131$-$1231 end. An anisotropy of $\pm0.2$ that is constant with radius costs at most nine per cent for the $23$ lenses in the two mass models tested for them in Section~\ref{sec:direct}, and one that varies within these limits can, at the level of the Jeans equation, move $H_0$ by up to forty per cent of the isotropic value if the density falls outward (Table~\ref{tab:intervals}), so its variation is the quantity to measure. When finitely many images are observed, there are for every finite number of velocity moments galaxies in which the freedom remains, with all delays in the same proportion, although each moment may reduce it. For flattened galaxies the unknown inclination adds a scatter and a mean shift. Added in quadrature they give an error of about $4$ to $13$ per cent for one lens, depending on shape and size.

For lensing mass the outcome is more favourable. The largest total magnification that a given mass can produce without an outer field, the least mass behind an observed brightening (for a sheared image, if the clump lies inside it), and, up to the tide of the mass outside, the mass of a ring of any shape are all bounded without a mass profile, once the radius of the source is known.

Several questions remain open. We do not know the full range of $H_0$ among twins with positive distribution functions, or whether the complete velocity distribution fixes $H_0$. Twins of flattened galaxies were not studied. In an outer shear we have an upper bound on the brightening by a clump only for a connected image that contains all of the clump. At saddle points of the arrival time we have no bound on the effect of a clump.

\section*{Acknowledgments}
This work was done overwhelmingly by AI models, under author's supervision and steer, variously using Anthropic's Claude, OpenAI's ChatGPT and Google's Gemini. The author assumes full responsibility for the correctness of this manuscript.

\end{document}